\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=6.24in,textheight=9.1in,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Stable Commutator Length in Coxeter Groups and Extension from Parabolic Subgroups},
 pdfauthor={Shiwei Chen},pdfsubject={MSC 2020: 20F55, 20F65, 20J06, 57M07}}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\DeclareMathOperator{\cl}{cl}
\DeclareMathOperator{\scl}{scl}
\DeclareMathOperator{\rl}{rl}
\DeclareMathOperator{\srl}{srl}
\DeclareMathOperator{\tl}{tl}
\DeclareMathOperator{\stl}{stl}
\DeclareMathOperator{\Pc}{Pc}
\DeclareMathOperator{\Def}{def}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\core}{core}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}
\newcommand{\Hyp}{\mathbb H^2}
\newcommand{\Qh}{\mathcal Q}
\newcommand{\Ext}{\mathcal E}
\newcommand{\calP}{\mathcal P}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\texttt{arXiv:#1}}}
\newcommand{\one}{\mathbf 1}

\begin{document}
\title[Stable commutator length in Coxeter groups]{Stable Commutator Length in
 Coxeter Groups and Extension from Parabolic Subgroups}
\author{Shiwei Chen}
\address{Nanjing Tech University, Nanjing 211816, China}
\email{zabc@njtech.edu.cn}
\renewcommand{\urladdrname}{ORCID}
\urladdr{https://orcid.org/0009-0001-2523-700X}
\date{December 19, 2026}
\thanks{Copyright \copyright\ 2026 Shiwei Chen. Distributed under the MIT License.}

\begin{abstract}
In every Coxeter group of finite rank, stable commutator length has a
spectral gap on integral chains. We give an explicit bound and a zero
criterion in terms of powers of irreducible parabolic components.
Positivity passes from parabolic subgroups to the ambient group.
In fact, homogeneous quasimorphisms on a finite-rank parabolic admit
a bounded linear extension operator whose norm depends only on the
parabolic diagram, even in infinite ambient rank. Stable reflection
and torsion lengths have gaps in each finite-rank system. Across
right-angled Coxeter groups of rank $d$, the optimal element gap for
stable commutator length has order $1/d$, as witnessed by odd cycles.
We also prove an integral-chain gap for finite-index subgroups and a
label-independent bound of $1/1{,}720{,}320$ for triangle reflection groups.
\end{abstract}
\maketitle

\section{Introduction}

Let $(W,S)$ be a Coxeter system and $U$ a parabolic subgroup. A
commutator expression in $U$ is still one in $W$, so stable commutator
length can only decrease under inclusion. Can a positive value fall to
zero? Brandenbursky, Gal, K\k{e}dra and Marcinkowski
\cite[Remark~1.F]{BGKM} ask this for elements of standard parabolics.
Fournier-Facio, Lotz and Marquis \cite[Remark~1.14]{FFLM} ask the same
question in their study of stable reflection length. We prove that
positivity always survives. There is a quantitative version uniform
over all ambient groups containing a given finite-rank parabolic.

We use the presentation by involutions $s\in S$ with relations
$(st)^{m_{st}}=1$ for distinct $s,t$ with $m_{st}<\infty$. Each
off-diagonal label lies in $\{2,3,\ldots\}\cup\{\infty\}$. In the
diagram we draw precisely the pairs with $m_{st}\ne2$. A parabolic is
a conjugate of a standard subgroup $W_I=\langle I\rangle$, $I\subseteq S$.
Irreducible factors correspond to connected components. In finite rank
write $\Pc(w)$ for the least parabolic containing $w$. Its irreducible
factors give a commuting decomposition of $w$. For a standard factor
the symmetric form $B$ has diagonal 1 and entries
$B_{st}=-\cos(\pi/m_{st})$ off the diagonal, with $\pi/\infty=0$.
A factor is \emph{indefinite} if its form has a negative direction.

Write $\cl,\rl,\tl$ for length in commutators, reflections (conjugates
of generators), and torsion elements. The prefix $\mathrm{s}$ indicates
stabilization, with the normalization in Section~\ref{sec:lengths}.
An integral chain is a finite sum $c=\sum_i g_i$, allowing repetitions
and writing negative coefficients using inverses. Every such chain in
a Coxeter group is a real boundary, since the abelianization has exponent
dividing two.

\subsection{The zero criterion}
Call an element \emph{achiral} if some positive power is conjugate to
its inverse, and \emph{chiral} otherwise. Apply the following test to $c$.
\begin{enumerate}
\item Split each $g_i$ into the components of $\Pc(g_i)$. Keep the
infinite-order chiral components in indefinite factors.
\item Group the retained components by commensurability up to conjugacy
and sign. In each class choose a reference $v$. Give a member $u$ weight
$q/p$ if $xu^px^{-1}=v^q$ for some $x\in W$ and nonzero $p,q\in\Z$.
\item Sum the weights separately in each class.
\end{enumerate}
The ratios are well defined and whether a sum vanishes is independent
of the reference. We prove this in Section~\ref{sec:collect}.

For finite $d=|S|>0$ put
\[
 R=\Z[2\cos(\pi/m_{st}):s\ne t,\ m_{st}<\infty],
 \qquad D=\rank_{\Z} R .
\]
Reduce the geometric representation modulo $3R$. Let $E$ be the
maximum element order in its image and $\kappa$ the largest orbit
size under conjugation on the reduced reflections.

\begin{mainthm}[Integral chains and parabolic positivity]\label{thm:A}
For every finite-rank Coxeter system, $\scl_W(c)=0$ exactly when all
the class sums vanish. If $\scl_W(c)>0$, then
\begin{equation}\label{eq:gap}
 \scl_W(c)\ \ge\ \delta_W:=\frac{1}{12\kappa E(d+2)}
 \ \ge\ \frac{1}{6(d+2)(3^{dD}-1)^2}.
\end{equation}
For an integral chain in any parabolic $U$ one has
$\scl_U(c)>0$ if and only if $\scl_W(c)>0$.
For an element $w$ the positive case occurs exactly when at least one
component is retained. In that case
\[
 \srl_W(w)\ge\stl_W(w)\ge 2\scl_W(w)\ge 2\delta_W.
\]
Otherwise the reflection lengths of all powers of $w$ are bounded.
\end{mainthm}

The empty system has only zero values. The strict gap requested in
\cite[Question~1.17]{FFLM} holds with $C(W)=\delta_W$ for $d>0$.
The reflection-length growth dichotomy, exact parabolic restriction
for reflection length, and the element criterion in irreducible
indefinite type with full parabolic closure are due to
\cite[Theorem~A, Lemma~1.13 and Theorem~2.3]{FFLM}. Theorem~\ref{thm:A}
also gives the boundedness or quasimorphism dichotomy of
\cite[Definition~1.E and Theorem~5.B]{BGKM} without a restriction on
the braid labels.

\subsection{Varying the group}
In a right-angled Coxeter group (RACG) all labels are $2$ or $\infty$.
Chen and Heuer \cite[Theorem~6.16 and Corollary~6.18]{CH} obtained a
chain gap depending on the length of an opposite path. Their
Question~6.17 asks for a single positive element gap over all RACGs.
The answer is negative.

\begin{mainthm}[Odd cycles]\label{thm:B}
In every rank-$d$ RACG, positive integral-chain $\scl$ is at least
$1/(12(d+2))$. For the RACG with diagram $C_{2m+1}$, $m\ge2$,
there is a Coxeter element $g$ such that, with $N=\lceil m/2\rceil$,
\[
 \frac{1}{12(2m+3)}\le\scl(g)\le\frac1N,\qquad
 2\scl(g)\le\stl(g)\le\frac6N .
\]
In particular $g^2\in[W,W]$ has positive $\scl$ at most $2/N$.
The infima of positive element $\scl$, integral-chain $\scl$ and
element $\stl$ over rank-$d$ RACGs are each of order $1/d$.
\end{mainthm}

Our diagram is the complement of the commutation graph used in \cite{CH}.
The lower estimate also follows from their path bound. We give a
direct proof to isolate the role of the colors in \eqref{eq:gap}.
The examples do not give a vanishing sequence for $\srl$.

\newpage
\subsection{Extension}
Write $\Qh(G)$ for real homogeneous quasimorphisms on $G$, with
defect seminorm $\Def$. It is a norm for groups generated by torsion.

\begin{mainthm}[Extension from a parabolic]\label{thm:C}
Let $(W,S)$ have arbitrary rank, $I\subseteq S$ be finite and $U=W_I$.
There is a linear map $\Ext_I:\Qh(U)\to\Qh(W)$ satisfying
\[
  (\Ext_I\psi)|_U=\psi,\qquad
  \Def(\Ext_I\psi)\le C(I)\Def(\psi),
\]
where $C(I)\ge1$ depends only on the labeled diagram on $I$.
For every finite real chain $c$ in $U$,
\begin{equation}\label{eq:distortion}
 C(I)^{-1}\scl_U(c)\le\scl_W(c)\le\scl_U(c).
\end{equation}
Restriction $H_b^2(W;\R)\to H_b^2(U;\R)$ has a bounded linear
right inverse. These conclusions hold also for conjugates of $U$.
\end{mainthm}

Corollary~\ref{cor:coh} shows that $H_b^2(W;\R)$ is infinite
dimensional precisely when there is a finite irreducible indefinite
subdiagram, and is zero otherwise. Positivity of $\scl$ passes from any parabolic, even of
infinite rank. A single connected, locally finite diagram of infinite
rank can nevertheless have no positive element gap for $\scl$ or $\stl$.

\begin{mainthm}[Finite index and triangles]\label{thm:D}
Every finite-index subgroup $\Gamma$ of a finite-rank Coxeter group
has a positive lower bound on the finite positive values of integral-chain
$\scl_\Gamma$. Its zero criterion includes a sum over a finite group
acting on each affine translation lattice. There is a finite-index normal
subgroup in which every nonidentity element is detected by a homogeneous
quasimorphism, possibly a homomorphism.

For all rank-three Coxeter systems, independently of the labels,
\[
  \scl_W(c)>0\quad\Longrightarrow\quad
  \scl_W(c)\ge\frac{1}{1{,}720{,}320}
\]
for every integral chain $c$.
\end{mainthm}

\subsection{A parabolic with infinite centralizer}
Consider $S=\{a,b,c,d,e,f\}$ with labels
\begin{equation}\label{eq:six}
 m_{ab}=m_{ac}=m_{bc}=m_{ef}=\infty,\qquad
 m_{ad}=m_{bd}=m_{de}=3,
\end{equation}
and all other labels $2$. Put $P=\langle a,b,c\rangle=C_2*C_2*C_2$,
$g=abc$, $z=ef$. The odd path $a,d,b$ makes $a$ and $b$ conjugate
in $W$, since $(st)s(st)^{-1}=t$ at label 3. Their images in
$P_{\rm ab}$ are distinct, so $P$ is no retract. The infinite cyclic
group generated by $z$ centralizes $P$. On the trees used below, even
an entire projected axis for $g^4$ has an infinite pointwise stabilizer
in $W$. In Section~\ref{sec:six} we nevertheless obtain $\scl_W(g)\ge1/120$.

The key is that a short list of periods on a tree recovers a parabolic
\emph{as a subgroup}. After two such subgroups have been identified,
we can control a stabilizer inside their common subgroup. This
argument uses trees from disjoint walls as in Py \cite[Section~2]{Py}
and directed counts as in Clay, Forester and Louwsma
\cite[Section~6]{CFL}. Caprace and Marquis \cite[Theorem~E]{CM}
recover an irreducible parabolic from sufficiently separated transverse
walls for a fixed element. Here the number of periods is bounded by
the rank. The grouping of powers is related to the chiral classes
of Bestvina, Bromberg and Fujiwara \cite[Theorem~4.2]{BBF}.
We need an arithmetic estimate for their signed sums that is uniform
in the number of terms.

Sections~\ref{sec:lengths}--\ref{sec:racg} prove
Theorems~\ref{thm:A} and~\ref{thm:B} and give the corresponding
gap for product lengths in Corollary~\ref{cor:products}. Sections~\ref{sec:gates}--\ref{sec:extend}
construct the section of restriction. The proof uses a projection
bound internal to the source diagram and a modification of projection
sets due to Bestvina, Bromberg, Fujiwara and Sisto \cite{BBFS}.
Sections~\ref{sec:virtual} and~\ref{sec:triangles} give the two
arguments for Theorem~\ref{thm:D}.

\section{Lengths and quasimorphisms}\label{sec:lengths}

Use $[x,y]=xyx^{-1}y^{-1}$. The length of the identity is zero.
For a chain $c=g_1+\cdots+g_m$ in a group $G$, set
$R_n=g_1^n\cdots g_m^n$. If $c$ has zero image in $H_1(G;\R)$, its
image in the abelianization has finite order dividing some $b\ge1$.
We use
\begin{equation}\label{eq:def}
 \scl_G(c)=\lim_{\substack{n\to\infty\\ b\mid n}}
 \frac{1}{n}\min_{x_i\in G}
 \cl_G\left(\prod_{i=1}^m x_i g_i^n x_i^{-1}\right).
\end{equation}
Otherwise set $\scl_G(c)=\infty$. In a Coxeter group one may take $b=2$.
For $\tl,\rl$ on elements we divide the length of the $n$th power
by $n$ and take the limit over all positive integers.

Replacing one factor by a conjugate changes a product by multiplication
by a conjugate of a commutator. So does swapping two adjacent factors.
The minimum in \eqref{eq:def} therefore differs from $\cl_G(R_n)$ by
at most $m$. Gathering corresponding factors of $R_nR_k$ shows that
$\cl_G(R_n)+m^2$ is subadditive on multiples of $b$. This proves
existence of the limit, and common multiples show its independence
of $b$. Gathering repetitions and cancelling inverse pairs costs a
bounded number of swaps. The same subadditivity argument without
swaps gives the element limits for the other two lengths.

A quasimorphism $f:G\to\R$ has finite defect
$\Def(f)=\sup_{x,y}|f(xy)-f(x)-f(y)|$. Its homogenization is
\[
 \bar f(g)=\lim_{n\to\infty} f(g^n)/n,\qquad
 |\bar f(g)-f(g)|\le \Def(f),\qquad \Def(\bar f)\le 2\Def(f).
\]
Indeed $f(g^n)+\Def(f)$ is subadditive and bounded below linearly.
Iteration gives the middle estimate. Subsequences and the product
$g^ng^{-n}$ give homogeneity for all integer exponents. Conjugating
a power changes $f$ by an amount bounded independently of the power,
so $\bar f$ is conjugacy invariant. To see the last bound, expand
$(xy)^n$ as $x^n$ followed by $n$ conjugates of $y$. Multiplication
costs at most $n\Def(f)$ and replacing each conjugate value by
$\bar f(y)$ costs at most as much. Divide by $n$ and pass to the limit.
Homogenization is linear.

Every $\phi\in\Qh(G)$ is invariant under conjugation, vanishes on
torsion and is additive on commuting elements, the last assertion by
taking powers. Write $\phi(c)=\sum_i\phi(g_i)$. Since
$|\phi([x,y])|\le\Def(\phi)$, for $m>0$ and $b\mid n$ we have
\begin{equation}\label{eq:easy}
 n|\phi(c)|\le \big(2\cl_G(R_n)+m-1\big)\Def(\phi).
\end{equation}
For some applications we use generalized Bavard duality
\cite[Theorem~2.79]{Cal}, \cite[Theorem~1.2]{KKMMM}. On real
boundaries with finite support, the homogeneous continuous extension
of \eqref{eq:def} from rational chains satisfies
\begin{equation}\label{eq:bavard}
 \scl_G(c)=\sup_{\phi\in\Qh(G),\ \Def(\phi)>0}
       \frac{|\phi(c)|}{2\Def(\phi)} .
\end{equation}
Here continuity is on each finite-dimensional subspace, evaluation
is linear in $c$, and an empty supremum means zero. For elements of
a Coxeter group, $n|\phi(g)|\le \tl(g^n)\Def(\phi)$ by factoring
into torsion elements. This proves $2\scl\le\stl\le\srl$ as in
\cite[Lemma~1.15]{FFLM}.

\section{Parabolic closure and finite reduction}

Until Section~\ref{sec:extend} we work in finite rank. We include the
root arguments to keep track of which stabilizers and conjugators
are internal to a parabolic. For structural results on conjugacy and
centralizers in Coxeter groups see Marquis \cite[Section~9]{Mar}.

\subsection{Roots and walls}
Use the basis $(e_s)_{s\in S}$ of $\R^S$ and let
$s(v)=v-2B(v,e_s)e_s$. These isometries satisfy the defining relations.
At finite label $m$ the two-plane is positive definite, the product
is a rotation through $2\pi/m$ up to sign, and the common perpendicular
is fixed. Write $\ell$ for word length. Its parity changes under
multiplication by a generator, since sending all generators to $-1$
defines a character.

We recall the sign test. The vector $we_s$ has nonnegative coordinates
when $\ell(ws)>\ell(w)$ and nonpositive coordinates otherwise. Induct
on $\ell(w)$, the descent case following by applying the ascent case
to the shorter $ws$. In a nonempty ascent case choose a reduced word
ending in $t\ne s$. Among such words maximize the length $j$ of the
alternating suffix in $s,t$, and call the prefix $u$. At finite label
$m$ one has $j<m$ by the braid relation on the last $m$ letters.
Both $s,t$ are ascents of $u$, since a descent would cancel the first
letter of the suffix or extend it. Applied to $e_s$, the suffix gives
coefficients $b_j,b_{j+1}$ in some order, with
\[
 b_0=0,\qquad b_1=1,\qquad b_{i+1}=-2B_{st}b_i-b_{i-1}.
\]
This follows by successive reflections. They are nonnegative since
$b_i=\sin(i\pi/m)/\sin(\pi/m)$ at a finite label and $b_i=i$ otherwise.
Induction on $u$ proves the assertion. A nonidentity element has a
descent, proving faithfulness. Applying the same proof to a subset
of $S$ gives its standard presentation and equality of lengths, by
testing successive ascents of a reduced word in that subset.

The roots $we_s$ have squared norm 1. A pair $\{\alpha,-\alpha\}$
determines a reflection $r_\alpha$ uniquely and conversely, by its
$(-1)$-eigenspace. Call a root positive if its coordinates are
nonnegative. A generator changes only its own coordinate and hence
preserves positivity except on its simple root. A wall partitions
chambers $x\in W$ by the sign of $x^{-1}\alpha$. The edge $x,xs$
changes precisely the wall sign of $xe_s$. Along a reduced gallery
(edge path) from 1 each step changes a wall from the original side
to the other, by the sign test. Thus a reduced gallery from $x$ to
$y$ crosses each separating wall once and no others, by translation.
In particular every element inverts finitely many positive roots.
Also the representation is discrete, since a matrix close to the
identity cannot send any simple root to a negative root.

\begin{lemma}\label{lem:height}
There are finitely many positive roots of height (sum of coordinates)
at most any fixed $A$. A root supported on $I$ is a root of $W_I$.
Every nonzero coordinate of a positive root is at least one.
\end{lemma}
\begin{proof}
For a positive root $\alpha$ of height at most $A$,
$1=\sum_s\alpha_s B(\alpha,e_s)$ gives $B(\alpha,e_s)\ge1/A$
at some nonzero coordinate. Unless $\alpha=e_s$, reflection at $s$
preserves positivity and drops the height by at least $2/A$.
This reaches a simple root in boundedly many steps, without leaving
the original coordinate subspace. Reversing the descent increases
one coordinate at each step. On first becoming positive a coordinate
is a sum of neighboring coordinates with weights $-2B_{ij}\ge1$
on diagram edges. Induction gives the final assertion.
\end{proof}

\subsection{Intersections and normalizers}
For $x$ shortest in $W_I x W_J$, the map $x^{-1}$ sends simple roots
of $I$ to positive roots, and $x$ does likewise for $J$. The same
holds for positive roots of the corresponding subsystems by expansion.
Testing successive ascents shows that $\ell(ux)=\ell(u)+\ell(x)$
and $\ell(xv)=\ell(x)+\ell(v)$ for $u\in W_I$, $v\in W_J$. We have
\begin{equation}\label{eq:intersection}
 W_I\cap xW_Jx^{-1}=W_{I\cap xJx^{-1}}.
\end{equation}
Indeed if $ux=xv$ and $u\ne1$, choose a left descent $s\in I$ of $u$.
Then $v^{-1}x^{-1}e_s$ is negative by additivity. Since $v^{-1}$
changes only $J$-coordinates, the positive root $x^{-1}e_s$ is
supported on $J$. Expand $e_s$ as a nonnegative combination of the
positive roots $xe_j$, $j\in J$. Every term with nonzero coefficient
is supported on $\{s\}$, hence equals $e_s$ before scaling. Thus
$s\in xJx^{-1}$. Strip this descent and induct. The other inclusion
is immediate.

For a general representative $u x v$ the intersection changes by
conjugation by $u$ inside $W_I$. Thus an intersection is parabolic
inside either subgroup. Equality of the two subgroups in
\eqref{eq:intersection} forces $x$ to carry $J$ onto $I$, by the
formula in both directions and $S\cap W_I=I$. The latter follows
from the sign test. This proves invariance of rank and diagram. If a parabolic is
properly contained in another, it standardizes to a proper subset
of the latter's generators, so its rank is strictly smaller. A minimal-rank parabolic
containing any set is therefore its unique least parabolic, by
intersection. Internal and ambient closures agree. Components of a
standard diagram give a direct product by the presentation, and
transport of diagrams shows that the resulting factors of a parabolic
are intrinsic up to ordering. Each component of $w$ in $\Pc(w)$ has
full parabolic closure in its factor, since otherwise one could
replace that factor by a proper parabolic.

Write $I^\perp$ for generators outside $I$ commuting with every element
of $I$.
\begin{lemma}\label{lem:normal}
If $W_I$ is infinite irreducible and $W_J$ conjugate to it, then
$J=I$. Moreover $N_W(W_I)=W_I\times W_{I^\perp}$.
If $h$ has infinite order and $\Pc(h)=P$ is irreducible, then
$\Pc(h^j)=P$ for every nonzero $j$.
\end{lemma}
\begin{proof}
Take a shortest transporter in the double coset as above, so $x$ sends
the simple roots of $J$ onto those of $I$. For any such $x\ne1$ choose
a left descent $s$. It lies outside $I$. The negative root $x^{-1}e_s$
has a negative coordinate outside $J$, since $x$ takes the $J$-span
onto the $I$-span. For $u\in W_I$ the root $ue_s$ is positive, whereas
$x^{-1}ue_s=(x^{-1}ux)x^{-1}e_s$ stays negative by that outside
coordinate. Thus $W_I e_s$ is finite. If $s$ failed to commute with
some $i\in I$, subtracting $ie_s$ from $e_s$ would put $e_i$ in the
span of this orbit. Invariance and connectivity would put the whole
$I$-span there. The faithful action on that span would factor through
a finite permutation group, a contradiction. Thus $s\in I^\perp$.
The shorter $sx$ still transports the simple roots. Induction gives
$J=I$ and $x\in W_{I^\perp}$. Restoring the two end factors gives the
normalizer formula.

Inside $P$, the normalizer of any proper infinite irreducible
parabolic is proper parabolic by the formula and connectivity.
Now $h$ normalizes $\Pc(h^j)$ and permutes its irreducible factors.
There is an infinite factor, and every infinite factor is preserved,
since distinct ones standardize simultaneously to different infinite
types. Its normalizer inside $P$ contains $h$, so this factor is $P$.
\end{proof}

\subsection{Congruence and semidefinite factors}
The ring $R$ is generated by finitely many algebraic integers, each
a sum of a root of unity and its inverse. Monic relations give finite
generation over $\Z$, so $R$ is free of rank $D$ and
$\bigcap_j3^jR=0$. Also $1\notin3R$, since $1/3$ is no algebraic
integer. All representing matrices have entries in $R$. Let $H$
be the kernel of reduction modulo $3R$.

\begin{lemma}\label{lem:congruence}
The subgroup $H$ is normal, torsion-free and of finite index.
\end{lemma}
\begin{proof}
The target is finite, so only torsion-freeness needs proof.
If the kernel contained nontrivial torsion, taking a power would
give a matrix of prime order $p$ of the form
$1+3^j A$ with $j\ge1$ and some entry of $A$ outside $3R$.
Expand its $p$th power, subtract 1, divide by $3^j$ and reduce
modulo $3R$. For $p\ne3$ this gives $pA=0$ modulo 3, impossible.
For $p=3$ divide instead by $3^{j+1}$ to get $A=0$ modulo 3.
\end{proof}

Positive definite type is finite by discreteness and compactness.
Conversely a finite group preserves a positive definite form by
averaging. The fixed hyperplane of $s$ shows that its $s$th row is
a positive multiple of the $s$th row of $B$, with equal multipliers
on connected components by symmetry. Thus finite type is positive
definite. Call connected positive semidefinite singular type
\emph{affine}, including the infinite dihedral case.

\begin{lemma}\label{lem:semi}
In a positive semidefinite standard subgroup $U$, let $G=2B$ on
its own span. The kernel $T$ of the action modulo $\ker G$ is free
abelian of finite rank and finite index. Each $v\in U$ has bounded
reflection length on its powers, and some positive power has bounded
commutator length on all its powers.
\end{lemma}
\begin{proof}
Under any embedding of the coefficient field the absolute values
of the off-diagonal entries of $G$ cannot increase. Indeed, extend
to a common cyclotomic field. The conjugates of $2\cos(\pi/m)$ have
the form $2\cos(j\pi/m)$ with $j$ prime to $2m$. Comparison with
the original form on the vector of absolute coordinates shows that
the conjugated form is still positive semidefinite. Thus every entry
of $Gu$, $u\in U$, has absolute value at most 2 under every embedding,
by invariance and Cauchy--Schwarz. These algebraic integers have
bounded degree, so only finitely many occur, by bounding all coefficients
of their monic minimal polynomials. Hence the quotient action has
finite image. Each element of $T$ is $1+A$ where $A$ maps into
$\ker G$ and vanishes on it, since each reflection fixes the radical.
Such maps commute and $(1+A)^j=1+jA$. Finite generation follows from
finite index, proving the assertion about $T$.

For any abelian normal subgroup $T$ of finite index $b$, choose coset
representatives $t_i$ and define transfer by
\begin{equation}\label{eq:transfer}
 V(u)=\prod_{i=1}^b t_{\pi_u(i)}^{-1}u t_i,\qquad
 u t_i T=t_{\pi_u(i)}T .
\end{equation}
All factors lie in $T$. Expanding $V(uv)$ and reindexing by $\pi_v$
proves multiplicativity. On $a\in T$ this equals $\prod_i t_i a t_i^{-1}$
since inverse representatives induce the same list of conjugation
actions up to order. In $U$ the image has exponent dividing two.
Taking $a=v^b$ therefore gives
\begin{equation}\label{eq:affcom}
 v^{2b^2n}=\prod_{i=1}^b [a^{2n},t_i],
\end{equation}
as the product on the right is $a^{2bn}V(a)^{-2n}$. Each commutator
costs at most $2\rl(t_i)$ reflections. Finitely many remainders
suffice for all powers.
\end{proof}

\section{Recovering parabolics from tree segments}\label{sec:trees}

\subsection{One tree per color}
Color a wall by the matrix of its reflection modulo $3R$. The colors
form a finite $W$-set under conjugation, fixed pointwise by $H$. Two
distinct reflections of one color have product in $H\setminus\{1\}$
and hence of infinite order. Their unit roots satisfy
$|B(\alpha,\beta)|\ge1$, since otherwise their span is positive
definite, with the common perpendicular fixed, contradicting discreteness.

Two walls \emph{cross} if all four choices of signs occur at chambers.
Whenever $|B(\alpha,\beta)|\ge1$ for distinct walls, they cannot cross.
Choose signs with $B(\alpha,\beta)\le-1$. Alternating the two reflections
produces roots
\begin{equation}\label{eq:dihedral}
 b_{j+1}\alpha+b_j\beta,\qquad
 b_0=0,\quad b_1=1,\quad b_{j+1}=-2B(\alpha,\beta)b_j-b_{j-1}.
\end{equation}
Indeed they come alternately from the two starting roots by words of
length $j$ beginning on the left with $r_\alpha$ for $j>0$.
Here $b_{j+1}\ge b_j+1$, so the roots define infinitely many distinct
walls. A chamber seeing both initial roots positive and one seeing
both negative would be separated by all these walls.

For a color $C$, identify chambers having the same signs on all its
walls. Equivalently, collapse the components obtained by deleting the
edges of color $C$ from the Cayley graph, by the reduced gallery
property. Keep a single edge for each wall of $C$. Two gallery edges
crossing the same wall agree on each other wall sign of $C$, since
disagreement would give all four sectors. Thus endpoints are well
defined. This connected graph is a tree $T_C$, since each edge
separates by its own sign. Its edges retain the individual reflections
as labels. The maps $\pi_C:W\to T_C$ satisfy
\begin{equation}\label{eq:distance}
 \sum_C d_{T_C}(\pi_C(x),\pi_C(y))=\ell(x^{-1}y).
\end{equation}
Indeed a reduced gallery projects without repeating edges after
stationary steps are deleted. An element $w$ takes $T_C$ to $T_{wC}$
and conjugates the labels. An element of $H$ cannot invert an edge,
as it would take the root to its negative. The root is nonzero modulo
$3R$, being the image of a basis vector under an invertible matrix.

A tree isometry either has bounded orbits or translates on a unique
line, its axis. To see this minimize vertex displacement $p$. For
$p>0$ the paths to the forward and backward images of a minimizing
vertex cannot share the first edge, since moving along it reduces
displacement by two or gives an inversion when $p=1$. An inversion
fixes the edge midpoint. In the remaining case iterating gives a
line, and off the line the displacement increases by twice the
distance to it. Every nonempty invariant subtree contains this line,
by considering segments between opposite iterates. Denote translation
length by $\tau_C$, setting it to zero for bounded orbits.
An infinite-order $a\in H$ translates in at least one tree, by
\eqref{eq:distance} and finiteness of word balls.

A \emph{residue} $xW_I$ has stabilizer $P=xW_Ix^{-1}$ for left
multiplication. Its image in $T_C$ is a subtree whose edge labels
are precisely the reflections of $P$ of color $C$. Indeed internal
gallery edges have such labels, and each reflection in $P$ preserves
the residue and switches sides of its wall. A gallery in the residue
therefore crosses it. This also shows that every reflection in $P$
lies in one irreducible factor. If $a\in H\cap P$ translates, its
axis labels belong to $P$.

On a finite segment the parabolic closure of all labels equals the
closure of the extreme labels. Every residue for a parabolic containing
the two extreme reflections projects onto a subtree containing both
edges, and thus all intervening edges. For distinct extreme edges
this closure is infinite irreducible. The reflections have infinite-order
product, so they cannot belong to different factors, and minimality
excludes unused factors.

\subsection{An internal stabilizer estimate}
For a vector $v$ with positive coordinates we will use the identity
\begin{equation}\label{eq:dirichlet}
 B(y,y)=\sum_{i<j}(-B_{ij})v_i v_j
 \left(\frac{y_i}{v_i}-\frac{y_j}{v_j}\right)^2
 +\sum_i\frac{(Bv)_i}{v_i}y_i^2 ,
\end{equation}
obtained by expanding the squares.

\begin{lemma}\label{lem:central}
Let $r,s$ label distinct edges of the same color and suppose
$P=\Pc(r,s)$ is indefinite. Then $C_P(r)\cap C_P(s)$ is finite.
\end{lemma}
\begin{proof}
Standardize $P=W_I$ and use its own roots. Choose independent roots
$\alpha,\beta$ of $r,s$ with $B(\alpha,\beta)\le-1$.
Some chamber in $P$ sees equal signs, since otherwise the partitions
would coincide, impossible on an edge crossing just one wall. Reverse
both signs if necessary and change chambers in $P$ to make both roots
positive. Minimize their height sum among such simultaneous translates
by Lemma~\ref{lem:height}.

All coordinates of $v=\alpha+\beta$ in $I$ are positive. A missing
coordinate would put both reflections in a proper standard parabolic.
If $e_i$ is either root, $B(v,e_i)\le0$. For every other $i$,
reflection preserves positivity of both, so minimality gives the same
inequality. Put $Z=\{i:(Bv)_i=0\}$. If $Z=I$,
\eqref{eq:dirichlet} would contradict indefiniteness. On vectors
supported on $Z$ the last sum vanishes. Equality in the first sum
forces all ratios to be constant by connectivity, hence zero since
$Z\ne I$. Thus $W_Z$ is finite.

If $xv=v$ and $i$ is a left descent of $x\in P$, then
$B(v,e_i)=B(v,x^{-1}e_i)\ge0$ by negativity of the root on the right.
So $i\in Z$. Stripping descents proves that the stabilizer of $v$
is $W_Z$. The simultaneous centralizer acts by signs on the two root
lines, and the kernel fixes $v$. This proves finiteness.
\end{proof}

Both restrictions matter. In \eqref{eq:six} all labels from $P$ commute
with $z$. In affine type with three labels 3 let $h=(abc)^2$ and
$x=(bac)^2$. Direct reflection multiplication gives
\[
 h=1+3\one(1,0,-1),\qquad x=1+3\one(0,1,-1),
 \qquad \one=(1,1,1)^t .
\]
The two shears commute and $x$ commutes with $a$. The distinct
reflections $a,hah^{-1}$ have the same color and generate an infinite
subgroup, so their closure is the whole group since every proper
standard subsystem is finite. Yet $x$ has infinite order and
centralizes both.

\begin{lemma}[Recovery]\label{lem:recovery}
Suppose $a\in H$, $P=\Pc(a)$ is infinite irreducible of rank $r$,
and $a$ translates by $p>0$ on $T_C$. Every segment of $rp$ edges
on the axis has labels with parabolic closure $P$. If $P$ is indefinite, the pointwise
stabilizer of the segment in $H\cap P$ is trivial, and
$C_{H\cap P}(a)$ is infinite cyclic.
\end{lemma}
\begin{proof}
From the first edge $e$ in the forward direction form the closures
$P_j$ of the labels of $e,ae,\ldots,a^j e$. They lie in $P$, start in
rank one, and are infinite irreducible for $j\ge1$. If $P_j=P_{j+1}$,
then $aP_ja^{-1}\subseteq P_j$ and ranks give equality. This cannot
occur at $j=0$, and for $j\ge1$ the normalizer argument of
Lemma~\ref{lem:normal} forces $P_j=P$. Hence $P_{r-1}=P$.
The required edges fit since $(r-1)p+1\le rp$.

Fixing the extreme edges centralizes their labels, so
Lemmas~\ref{lem:central} and~\ref{lem:congruence} give the stabilizer
assertion. Each centralizing element preserves the axis and its ends,
since an end exchange inverts a translation there. Its signed
displacement is an integer, and this homomorphism has trivial kernel
by the stabilizer assertion. Its image contains $p$.
\end{proof}

\begin{lemma}[Comparison]\label{lem:compare}
Let $a,b\in H$ have irreducible indefinite closures $P,Q$, with
$\rank Q\le r=\rank P$. Suppose $a,b$ translate by $p,q>0$ on
$T_C,T_{C'}$ respectively. If $x\in W$ takes a forward segment of
$(r+2)p$ edges on the first axis into the second, then $xPx^{-1}=Q$.
If also $q\le p$, then
\begin{equation}\label{eq:compare}
 b^p=(xax^{-1})^{\eta q},
\end{equation}
where $\eta=1$ for matching orientations and $\eta=-1$ otherwise.
\end{lemma}
\begin{proof}
By recovery, $xPx^{-1}$ is the closure of the translated labels.
All belong to $Q$, so ranks force equality without any bound on $q$.
Now $a'=xax^{-1}$ and $b$ lie in $H\cap Q$. Orient the overlap
by $a'$. Reading $[a',b]$ from right to left gives partial shifts
\[
 0,\quad-\eta q,\quad-p-\eta q,\quad-p,\quad0.
\]
Their range is $p+q$. The starting positions for which all moves
stay inside the overlap form an interval of length at least
$(r+2)p-(p+q)\ge rp$. The commutator fixes that interval pointwise,
so it is trivial by Lemma~\ref{lem:recovery}. Injectivity of signed
displacement on $C_{H\cap Q}(a')$ gives \eqref{eq:compare}.
\end{proof}

For example in $C_2*C_2*C_2$ the word $((abc)^{4n}ab)^3$ contains
$n$ periods of $(abc)^4$, for arbitrary $n$. Both words reduce to the
identity modulo 3 in the reflection representation, and all their
positive powers are reduced. In every active color the longer gallery
therefore contains these projected periods. No nonzero powers are
conjugate, since the cyclic letter counts of one word are balanced
and those of the other are not. This illustrates the use of $q\le p$
in the second assertion.

\subsection{Directed counts}\label{sec:count}
Let $\Lambda\le W$ and fix a directed tree segment $\sigma$ of
positive length. For vertices $u,v$ in one tree let $N(u,v)$ be the
maximum number of pairwise edge-disjoint directed $\Lambda$-translates
of $\sigma$ in the oriented path $[u,v]$. Only copies in that tree
are allowed. For $y\in[u,v]$,
\[
 0\le N(u,v)-N(u,y)-N(y,v)\le1,
\]
since at most one copy straddles $y$. Thus $f(u,v)=N(u,v)-N(v,u)$
has absolute splitting error at most one. Splitting at the median
of a tree triangle gives triangle error at most three.

Sum $f(\pi_C(x),\pi_C(y))$ over the $\Lambda$-orbit of the pattern
color to obtain $F(x,y)$. This is invariant under simultaneous left
multiplication by $\Lambda$, and the orbit has size at most $\kappa$.
The homogenization $\phi_\sigma$ of $w\mapsto F(1,w)$ on $\Lambda$
has defect at most $6\kappa$. For $b\in H\cap\Lambda$ one may compute
its value using a different base vertex in each tree. Indeed two
triangle errors and the two endpoint terms cost a bounded amount
independent of the power, by invariance under $b$. Bounded orbits
contribute zero and for a translation one may count on its axis.

\section{Collecting powers and proving the gap}\label{sec:collect}

\subsection{The denominator in one class}
For every infinite-order $u$ take $M>0$ with $u^M\in H$.
Equation~\eqref{eq:distance} gives
\[
 \lim_{n\to\infty}\frac{\ell(u^n)}{n}
   =\frac1M\sum_C\tau_C(u^M)>0 .
\]
Indeed the displacement formula gives the limit along multiples of
$M$, and intermediate exponents change length by a bounded amount.
The limit is conjugacy invariant and scales by the absolute value of
the exponent. In particular conjugate powers of one infinite-order
element have equal absolute exponents.

Power equalities can be raised to common multiples and composed.
This proves transitivity of the relation in the zero test, invariance
of achirality within a class, and multiplicativity of the ratios.
Their absolute values are fixed by the length limits. Two possible
signs would give conjugate opposite powers of the reference, contrary
to chirality. Changing reference thus multiplies all weights in a
class by the same nonzero rational number.

Fix one class of retained components $u_i$ with reference $v$.
Conjugate the $u_i$ separately, keeping the notation, so that
\[
  u_i^{n_i}=v^N,\qquad n_i\in\Z\setminus\{0\},\quad N>0,\quad v^N\in H.
\]
Take a common multiple on the reference side and enlarge it to
ensure the last condition. Each $u_i$ has the same closure
$P=\Pc(v^N)$ by Lemma~\ref{lem:normal}. Put
\[
 L=C_P(v^N),\qquad Z=H\cap L=\langle z\rangle .
\]
Here $Z$ is infinite cyclic by Lemma~\ref{lem:recovery}. It is normal
of finite index in $L$ and central there, since $L$ fixes the nonzero
power $v^N$ of $z$ by conjugation. Also $\Pc(z)=P$.

Identify $Z$ with $\Z$ by $z\mapsto1$. Transfer \eqref{eq:transfer}
from $L$ to $Z$, divided by $[L:Z]$, gives a homomorphism
$t:L\to\Q$ with $t(z)=1$. Its image contains $\Z$ and is contained
in $[L:Z]^{-1}\Z$, hence equals $e^{-1}\Z$ for some positive integer
$e$. Choose $y\in L$ with $t(y)=1/e$. If $j$ is the order of its
reduction, then $y^j\in Z$, so $e\mid j$ and $e\le E$. Every
$u_i\in L$ has a power in $Z$, whence
\[
 \phi(u_i)=t(u_i)\phi(z),\qquad
 \frac{t(u_i)}{t(v)}=\frac{N}{n_i}
 \qquad(\phi\in\Qh(W)).
\]
Consequently a nonzero sum of $t(u_i)$ has magnitude at least $1/E$.
This bound is taken separately in each class.

\subsection{A single surviving class}
Discarded components evaluate to zero on every homogeneous
quasimorphism by finite order, achirality or \eqref{eq:affcom}.
Adding on commuting factors and inverting the chosen generators when
necessary gives, simultaneously for all $\phi\in\Qh(W)$,
\begin{equation}\label{eq:collected}
 \phi(c)=\sum_{i=1}^s m_i\phi(z_i),
 \qquad m_i\in\Q,\quad m_i\ge1/E .
\end{equation}
There is one $z_i\in H$ for each nonzero class sum. The $z_i$ are
chiral with irreducible indefinite closures and pairwise inequivalent.

Suppose $s>0$. First maximize the rank $r$ of the closures, then
maximize the translation length $p$ among all the tied $z_i$ and
\emph{all} their colors. Let $a$ realize this maximum. Choose a
forward segment $\sigma$ of length $(r+2)p$ on that axis and count
with $\Lambda=W$. On an axis of a smaller-rank $z_i$ no translate
can occur in either direction by the first part of
Lemma~\ref{lem:compare}, regardless of its period. For equal rank
the competing period is at most $p$, so \eqref{eq:compare} excludes
all other classes. A reversed copy on any axis of $a$ would give
conjugate opposite powers by the length limit, contradicting chirality.
Thus all contributions on $a$ are nonnegative. On the selected axis,
translates by $a^{(r+2)j}$ pack consecutively. We obtain
\[
 \phi_\sigma(a)\ge\frac1{r+2},\qquad
 \phi_\sigma(c)\ge\frac1{E(r+2)},\qquad
 \Def(\phi_\sigma)\le6\kappa .
\]
Applying \eqref{eq:easy} and dividing by $n$ proves the first
inequality in \eqref{eq:gap}. In particular the number of terms in
$c$ has disappeared before any numerical estimate is made.

For completeness the zero implication has a direct commutator proof.
Suppose all sums vanish. Split $R_n$ into powers of its commuting
components. Work along even multiples of a fixed integer chosen for
this finite list. Finite components disappear, semidefinite ones
cost boundedly many commutators by \eqref{eq:affcom}, and for
$xu^jx^{-1}=u^{-j}$ one has $u^{2jk}=[u^{jk},x]$.
For each retained class make $n$ divisible by all $|n_i|$ above.
After the individual conjugations its factors multiply to
$(v^N)^{\sum_i n/n_i}=1$. Conjugating and gathering the factors
costs only boundedly many commutators by Section~\ref{sec:lengths}.
Thus the limit is zero. The empty chain also has value zero.

\subsection{Numerical bounds}
The reduced image embeds in $\GL_{dD}(\F_3)$ by its action on
$(R/3R)^d$. On an elementary divisor of degree $f$ and multiplicity
$a$ (a block for the $a$th power of an irreducible polynomial of
degree $f$), the order divides
$(3^f-1)3^{\lceil\log_3 a\rceil}$. Indeed the first factor kills the
semisimple part over $\F_{3^f}$ and the second kills the remaining
unipotent part by the binomial formula. Since
$3^{\lceil\log_3 a\rceil}\le3^{a-1}$, the bound is at most $3^{fa}-1$.
Multiplying over blocks gives $E\le3^{dD}-1$. A reflection matrix
is determined by a root up to sign by
$r_\alpha=1-\alpha(\alpha^t 2B)$. A reduced root is nonzero and
different from its negative. Hence $\kappa\le(3^{dD}-1)/2$, proving
the second bound in \eqref{eq:gap}.

If $m$ is the largest finite off-diagonal label (take $m=2$ if
absent), one may replace $D$ in that bound by
\[
 D_*=\min\left\{m^{\binom d2},\
      \varphi\big(2\lcm(1,\ldots,m)\big)\right\},
\]
where $\varphi$ is Euler's totient. The rational span of $R$ is a
field since it is a finite-dimensional domain. Each generator has
degree at most its label, and all lie in the common cyclotomic field
of the displayed conductor.

\subsection{Parabolics and individual elements}
For $c$ in a parabolic $U$ we may assume $U$ standard. Closures and
factors agree internally and externally. Suppose nonzero powers of
two infinite-order components with irreducible closures are conjugate
in $W$. Standardize their closures separately inside $U$. By
Lemma~\ref{lem:normal} the powers have the same closures as the original
components, the two standard types coincide, and the transporter
acts on this factor by an inner automorphism. Thus a conjugator exists
in $U$. This includes reversal of a power and preserves all class
weights. The zero criteria in $U$ and $W$ agree.

For a single element no two retained components can cancel, since
their distinct infinite factors standardize simultaneously and cannot
be conjugate. If none survive, the same finite, semidefinite and
achiral formulas used above bound $\rl(w^n)$ independently of $n$,
using $\rl([u,x])\le2\rl(x)$ and finitely many remainders in each
factor. Otherwise the detector above gives positive $\scl$. This
completes the proof of Theorem~\ref{thm:A}.

\begin{corollary}[Product lengths]\label{cor:products}
Suppose a symmetric conjugation-invariant generating set $Y$ contains
the reflections and every member is a product of at most $b\ge1$
torsion elements. Then either $\ell_Y(w^n)$ is bounded or its stable
length is at least $2\delta_W/b$, with the same zero set as $\scl$
on elements.
\end{corollary}
\begin{proof}
Use $\tl(w)/b\le\ell_Y(w)\le\rl(w)$. For the set of all products
of at most $b$ torsion elements, grouping factors gives exactly
$\lceil\tl(w)/b\rceil$ before stabilization, and thus $\stl(w)/b$
afterwards. The same argument works for products of reflections.
For any symmetric conjugation-invariant generating set consisting
of torsion elements the assertion holds with $b=1$, even without
the containment hypothesis, since
$\ell_Y\le(\max_{s\in S}\ell_Y(s))\rl$ in finite rank.
\end{proof}

\subsection{The six-generator example}\label{sec:six}
Return to \eqref{eq:six}. In $P$ a reduced spelling has no equal
adjacent letters. Uniqueness follows by acting by insertion with
cancellation on reduced words. Two cyclically reduced words of length
at least two are conjugate precisely up to cyclic rotation. Indeed
conjugating by a letter at one end rotates the word, while a letter
cancelling at neither end wraps it. In the latter case the remaining
reduced conjugator creates no cancellation and cyclic reduction
removes the wrapping. Hence $g=abc$ has no power conjugate to its
inverse in $P$, and has full parabolic closure there. Its form is
indefinite since $B(\one,\one)=-3$ on these three coordinates.

Here $D=1$. We detail the small color computation. For a column
$v\in\F_3^6$ let $[v]$ be the lexicographically smaller of $v,-v$
using representatives $0,1,2$. Start with the six coordinate vectors
and repeatedly adjoin
\[
 [v-(2Bv)_i e_i]\qquad(v\text{ in the previous set},\ i=1,\ldots,6).
\]
The following are the successive new columns, with entries concatenated.
Each row uses every column obtained earlier, including the initial six.
The next step adds none.
\[
\begin{array}{c|l}
 1&000012,\ 000110,\ 010100,\ 012000,\ 100100,\ 102000,\ 120000\\
 2&000112,\ 010110,\ 012100,\ 100110,\ 102100\\
 3&010112,\ 012110,\ 100112,\ 102110,\ 112100\\
 4&012112,\ 102112,\ 112110\\
 5&112112,\ 112210\\
 6&112212\\
 7&112222
\end{array}
\]
Thus at most 30 colors occur. Distinct reduced lines give distinct
matrices by the $(-1)$-eigenspace. Direct multiplication gives
$g^4,z^3\in H$, and the successive wall columns along $(abc)^4$ are
\[
 (100000,\ 120000,\ 012000,\ 001000)
\]
repeated three times. The bi-infinite periodic gallery is reduced,
so $g^4$ translates by three on each of these four lines. All their
edges have labels in $P$, hence are fixed pointwise by $z^3$ since
it preserves colors, centralizes $P$ and has no inversions.
In particular $g^4$ and $g^4z^3$ act identically on these lines.
Their nonzero powers have closures of ranks three and five respectively.
Indeed inside $P\times\langle e,f\rangle$ every parabolic splits as
a product of parabolics, and the nonzero powers of $z$ have full
parabolic closure in the second factor. Thus the two motions on this
line agree even though no nonzero powers are conjugate.

Take all forward consecutive pairs on these four lines and all their
$W$-translates. We claim that none is a reverse pair. Consecutive
projected edges come from positions $i,i+4$ in the periodic spelling
$(s_i)$ of $abc$. After removing the common prefix and cyclically
rotating, the product of their labels reads
\[
 s_i s_{i+1}s_{i+2}s_{i+3}s_{i+4}s_{i+3}s_{i+2}s_{i+1}.
\]
It is cyclically reduced and uses all three letters. Hence the two
labels have closure $P$, by the conjugacy test above. Any transporter
between two such pairs normalizes $P$, so preserves each internal
reflection class by Lemma~\ref{lem:normal}. The ordered classes are
$ab,bc,ca$, disjoint from their reverses.

Sum $+1$ for each forward pair and $-1$ for each reversed pair along
a tree path, allowing overlaps. At a split at most one pair straddles
the cut. The median argument of Section~\ref{sec:count} again gives
a homogenized defect at most $6\cdot30$. On each active line the path
for $g^{4n}$ has $3n-1$ forward pairs and none backward, with the
base vertex on the line. All other trees contribute zero. Thus
\[
 \phi(g)=3,\qquad \scl_W(abc)\ge\frac{3}{2\cdot6\cdot30}
 =\frac1{120}.
\]
For comparison \eqref{eq:gap} gives $1/2{,}096{,}640$ for any positive
integral chain here since $E\le728$. On the chain
\[
 c_j=(g^5z^2)+(d g^{-3}d^{-1})+((ed)g^{-j}(ed)^{-1})
\]
the pair count gives $3(2-j)$, since $z$ is reversed by $e$.
The zero test gives $\scl(c_2)=0$.

\section{Odd cycles and the right-angled gap}\label{sec:racg}

Heuer \cite{Heu} proved the sharp $1/2$ gap on nonidentity elements
of the commutator subgroup of a right-angled Artin group. The graph
product gap of Chen and Heuer \cite[Section~5]{CHgraph} for vertex
groups without 2-torsion leaves open the behavior of involutions.
We first derive a rank bound for RACGs and then construct small
positive values using a deletion argument related to
\cite[Lemma~6.13]{CH}.

\subsection{Invariant colors}
Color each reflection by the generator to which it is conjugate.
These $d$ classes are distinct by abelianization, and each is
$W$-invariant. The form is integral and every generator acts as the
identity modulo 2. Thus for two roots of the same color the pairing
is odd, being congruent to $B(e_s,e_s)$ modulo 2. In particular its
absolute value is at least one, and for distinct walls the product of
the reflections has infinite order by the unbounded recurrence
\eqref{eq:dihedral}. The tree construction applies to the whole
group. Inversions give bounded orbits and do not affect counts along
translation axes.

We justify the stronger stabilizer assertion needed without $H$.
In a RACG the centralizer of $s$ is the standard subgroup on its
star, meaning $s$ and the other letters commuting with it. Recall
the following word rule. Modulo interchanges of commuting neighbors,
a spelling is reduced precisely when no two copies of the same letter
can be made adjacent. To see this, take the classes of spellings
satisfying the latter condition. Right multiplication by a letter
deletes its movable final occurrence if one exists and otherwise
appends it. A movable occurrence is unique, and the test of whether
all following letters commute with it is unchanged by allowed swaps.
Deletion leaves a reduced class by moving the letter to the end first.
These operations are involutions. For distinct commuting letters,
neither operation changes whether the other has a movable occurrence,
and the two operations commute. Thus they define a right action of
the presentation. Applying it to the empty word proves the rule and
uniqueness up to swaps.

Shorten a conjugator $w$ on the right by the star subgroup. If
the resulting minimal word is nonempty, $wsw^{-1}$ is reduced.
Indeed any cancellable pair across the center would give a letter
commuting with $s$ movable to the end of $w$, and cancellation with
the center would give a movable $s$. Both violate minimality. This
proves the centralizer formula. Thus in an irreducible indefinite
$P$ the simultaneous centralizer of two reflections with closure $P$
is parabolic, by intersection inside $P$. If nontrivial it contains
a reflection, whose own centralizer is a proper conjugate of a star
subgroup of $P$ containing both reflections. This contradicts their
closure.

Consequently recovery, comparison and cyclicity of the internal
centralizer hold with $H=W$ for these trees. Each class is collected
directly in an infinite cyclic centralizer, giving integral coefficients
in \eqref{eq:collected}. Each pattern uses one invariant tree and
costs defect at most six. The proof of Theorem~\ref{thm:A} now gives
$1/(12(d+2))$ on positive integral chains.

\subsection{A short product of reversible blocks}
Use generators $s_0,\ldots,s_{2m}$ in cyclic order on the
noncommutation cycle, with $m\ge2$. Put
\[
 \begin{gathered}
 v=2m,\qquad u=m-1,\qquad N=\lceil m/2\rceil,\\
 A=s_0s_2\cdots s_{2m-2},\qquad B'=s_1s_3\cdots s_{2m-1},\\
 h=AB',\qquad g=h s_v,\qquad
 k=h\text{ with }s_u\text{ deleted},\qquad l=k s_v .
 \end{gathered}
\]
Every edge defines a retraction onto $C_2*C_2$ by killing all other
generators. The image of $g$ is a nonzero translation. In the infinite dihedral group the even words are translations
and commute with each other. A conjugator reversing a nonzero power
must therefore have odd total parity on the two endpoints of every
edge. Writing its individual parities as $x_i$
gives $x_i+x_{i+1}=1$ modulo 2 around the cycle. Summation contradicts
oddness of the cycle. Also the abelianization vector of $g$ is all
ones, so no proper parabolic contains it, and
$B(\one,\one)=-(2m+1)$. The lower bound just proved applies.

The upper bound follows from the identity
\begin{equation}\label{eq:deletion}
 g^N=h^N k^{-N}l^N.
\end{equation}
Indeed $h^{-N}(h s_v)^N$ is the product of $h^{-j}s_v h^j$ in
decreasing order $j=N-1,\ldots,0$. Conjugation by either commuting
layer $A,B'$ enlarges the set of letters used by at most one graph
step. Letters of the layer outside the closed one-neighborhood
commute through the word and through the rest of the layer, then
cancel. At every step in the $2j$ layers the letter $s_u$ can be
omitted since
\[
 2j\le2(N-1)<m=d_{C_{2m+1}}(u,v).
\]
Thus the ordered product is unchanged on replacing $h$ by $k$, and
equals $k^{-N}l^N$.

Each of $h,k,l$ lists the vertices of an induced forest once.
In a forest all orders are related by commutations and cyclic
rotations. To prove this, regard the order as a circular spelling and
remove a leaf, allowing an isolated vertex. By induction the shorter
circle can be rearranged as desired. If the removed leaf intervenes
in an adjacent interchange on the shorter circle, slide it past one
of the two letters, possible since it has at most one neighbor.
With the shorter circle fixed, the leaf can reach any gap without
passing its sole neighbor. This proves the assertion. In particular
each word is conjugate to the product listing one part of a bipartition
and then the other. Each part squares to one. Every power of a product
$ab$ of two involutions is again a product of at most two involutions,
since $a$ reverses $ab$ and $(ab)^j a$ squares to one.

It follows that $\tl(g^N)\le6$. Every homogeneous quasimorphism
vanishes on each of the three blocks in \eqref{eq:deletion}, giving
$N|\phi(g)|\le2\Def(\phi)$. Duality \eqref{eq:bavard} proves the upper
bound on $\scl$. Homogeneity gives the claim on $g^2$. A commuting
$C_2$ factor fills in even ranks with no change of $\scl$ or $\stl$
on the given elements, by inclusion and projection. This proves
Theorem~\ref{thm:B}. A commuting layer may require many reflections,
so the same argument gives no decay estimate for $\srl$.

\section{Projections to conjugate parabolics}\label{sec:gates}

We now construct the extension operator. Hull and Osin
\cite[Theorem~1.4]{HO} extend quasi-cocycles from hyperbolically
embedded subgroups. An infinite parabolic centralized by an outside
infinite direct factor need not even be almost malnormal.
Tao \cite[Theorem~1.3]{Tao} gives an extension criterion using
hyperbolicity of a relative Cayley graph and control on cycles.
Here we use the geometry of residues. For coning off wide regions
and for related consistency estimates in finite-rank Coxeter groups,
see Cashen, Chu and Tao \cite{CCTmodel} and
\cite[Section~4.2.6, Proposition~4.4]{CCThhg}. We will need constants
depending only on the source, including when outside labels vary.

\subsection{Coordinates and gates}
Assume first that $W$ has finite rank and $U=W_I$ is infinite
irreducible of rank $r$. For later use we allow affine $U$.
Give $U$ the left-invariant word metric $d_I$ generated by
\[
 Y_I=\bigcup_{J\subsetneq I}W_J.
\]
It gives every proper standard residue diameter at most one.
Let $\calP$ be the set of conjugates of $U$, or a subfamily invariant
under a subgroup $\Lambda\le W$ under consideration. For
$P=gUg^{-1}$ call $gU$ a fiber for $P$, with coordinates $gu\mapsto u$.

The \emph{gate} $p_A(x)$ to a residue $A$ is its unique chamber
nearest to $x$ in the ordinary word metric. Indeed, after translating
to a standard residue, take a shortest representative of the
appropriate coset. The one-sided length additivity preceding
\eqref{eq:intersection} gives
\[
 d(x,y)=d(x,p_A(x))+d(p_A(x),y)\qquad(y\in A)
\]
for ordinary distance $d$. This proves uniqueness. The gate retains
exactly the prescribed signs of $x$ on walls cutting $A$ (those with
both sides represented in $A$). Otherwise a gallery via the gate to
a chamber on the original side would repeat a wall. The remaining
signs are fixed on $A$. This also proves composition of gates for
nested residues.

By Lemma~\ref{lem:normal}, another fiber has the form $g t U$,
$t\in W_{I^\perp}$. Identify $gu$ with $gtu$. A path in the
perpendicular directions changes no $P$-wall sign, so the identified
gates agree for all $x$. The resulting metric space of identified
chambers is denoted $X_P$ and the gate by $p_P(x)$. Changing $g$ to
$gu_0t$ changes all coordinates by left multiplication by $u_0^{-1}$.
Thus the group acts by isometries between corresponding spaces and
the gates are equivariant. The union of all fibers is the enlarged
residue
\[
 R_P=gW_{I\cup I^\perp},\qquad \operatorname{Stab}(R_P)=N_W(P).
\]
For $P\ne Q$ put $\pi_P(Q)=p_P(R_Q)$. Also include a separately
tagged one-point domain for each chamber $x$, and put
$\pi_P(x)=\{p_P(x)\}$. Projections to a one-point domain are its
unique singleton. Projections of a domain to itself are unused.

\begin{lemma}\label{lem:gates}
The gate image of a residue in a residue is a residue. If the
stabilizer of a residue $A$ does not contain $P$, then $p_P(A)$ has
$d_I$-diameter at most one. In particular $\diam\pi_P(Q)\le1$ for
distinct $P,Q\in\calP$.
\end{lemma}
\begin{proof}
After translation put the target and source in nearest position
$W_J,xW_K$ with $x$ shortest in its double coset. Then $p_{W_J}(x)=1$.
Any wall separating two gates cuts both residues by the sign property,
so its reflection lies in their stabilizer intersection
$W_L$, $L=J\cap xKx^{-1}$, by \eqref{eq:intersection}. A reduced
gallery from 1 to any gate stays in $W_L$, since whenever the prefix
lies there, so does the next simple letter by its conjugated reflection.
Conversely each $t\in W_L$ is the gate of $tx$ by equivariance.

More generally, a reduced gallery in a fiber from $a$ to $b$ with
letter set $J\subseteq I$ has wall reflections generating $aW_Ja^{-1}$.
Indeed after conjugation by $a^{-1}$ one recovers the successive
letters from the reflections by stripping the already recovered
prefixes. Relative distance greater than one forces $J=I$. For
gates of chambers in $A$ all these walls cut $A$, proving the
second assertion.

Finally $P$ cannot lie in $N_W(Q)=Q\times Q^\perp$ for $P\ne Q$,
where $Q^\perp$ denotes the transported perpendicular factor.
Otherwise it is parabolic internally by intersection, hence lies in
one factor by irreducibility. The first gives equality by rank.
The second would standardize a conjugate of $W_I$ in $W_{I^\perp}$,
contradicting Lemma~\ref{lem:normal}. Apply the second assertion to
$R_Q$.
\end{proof}

\subsection{A bound for one coordinate}
A height bound would control every coordinate at once. The crossing
condition below will bound just one, while the others can be large.

\begin{lemma}\label{lem:coordinate}
For fixed finite $I$ and $A>0$, the positive values at most $A$
of any one coordinate of roots of $W_I$ form a finite set.
\end{lemma}
\begin{proof}
Reverse a height descent as in Lemma~\ref{lem:height}. Starting from
a simple root, each update increases just one coordinate. There is
a lower bound $\epsilon_I>0$ for every positive increment. Indeed
the increment is $2|B(\alpha,e_i)|$. If $0<|B(\alpha,e_i)|<1$, the
two reflections generate a finite group by discreteness on their
positive definite plane. Its order is at most the size $J$ of the
congruence image of $U$ in its own representation, by
Lemma~\ref{lem:congruence}. The angle is a multiple of $\pi/j$ for
some $j\le J$, as the product rotates through twice the angle.
Its distance from $\pi/2$ is at least $\pi/(2J)$, so
$\epsilon_I=1/J$ suffices by $\sin t\ge 2t/\pi$ for $0\le t\le\pi/2$.
The other case $|B(\alpha,e_i)|\ge1$ is immediate.

Follow the dependencies of the final coordinate backwards. Mark it
and retain an update exactly when its coordinate is marked at that
stage. At each retained update mark all neighbors of that coordinate.
The old and new values sum to the weighted sum of the neighbors,
with each nonzero weight at least one. If the new value is at most
$A'$, each neighbor is at most $2A'$ since the old value is no larger.
Earlier values only decrease. Keeping each mark once made, at most
$r-1$ new marks are added, so every retained update ends at a value
at most $2^{r-1}A$. The number retained is at most
$r2^{r-1}A/\epsilon_I$. Deleting the others leaves the desired final
coordinate unchanged, since at each retained update all its inputs
have been traced back. There are finitely many initial roots and
retained words of this bounded length.
\end{proof}

\subsection{Crossing a single external wall}

\begin{lemma}\label{lem:external}
There is a constant $B_I$ depending only on the diagram on $I$ with
the following property. Let $t\notin P$ be a reflection which does
not commute with all of $P$. If every wall of a reduced gallery in
a $P$-fiber crosses the wall of $t$, the endpoints have relative
distance at most $B_I$.
\end{lemma}
\begin{proof}
Put the fiber in standard position $U$. The positive root $\beta$
of $t$ has a nonzero coordinate outside $I$ by
Lemma~\ref{lem:height}. Every root in $U\beta$ keeps this coordinate
and hence stays positive. Minimize height in this orbit, translating
the gallery by the same element of $U$. Then $b_i=-B(\beta,e_i)\ge0$
for $i\in I$.

Choose a strictly positive vector $v$ on $I$ with $B|_I v\le0$.
Indeed the symmetric nonnegative matrix $1-B|_I$ has largest eigenvalue
at least 1 since $U$ is infinite. A maximizing unit vector for its
quadratic form may be replaced by its coordinatewise absolute value,
and connectivity forces a nonnegative eigenvector to be strictly
positive. Some nonzero outside coordinate of $\beta$ is adjacent
to $I$. Otherwise the root lies in the subsystem on $I\cup I^\perp$
and hence entirely in the perpendicular factor, contrary to the
assumption on $t$. Positive coordinates are at least one also in the
ambient system. Extending $v$ by zero, we get
\[
 \sum_{i\in I}v_i b_i=-B(\beta,v)\ge\tfrac12\min_{i\in I}v_i,
 \qquad \max_{i\in I} b_i\ge
 \lambda_I:=\frac{\min_{i\in I}v_i}{2\sum_{i\in I}v_i}>0.
\]
Here the internal part contributes nonnegatively, and the outside
edge has $-B_{ij}\ge1/2$.

Fix a maximizing $i$. A positive internal root $\alpha$ of any gallery
wall has $|B(\beta,\alpha)|<1$ by the four-sector argument of
Section~\ref{sec:trees}. Since $-B(\beta,\alpha)=\sum_j b_j\alpha_j$
over $I$, it follows that $\alpha_i<1/\lambda_I$. Use the colors
of $U$ computed in its own representation. Among the gallery walls
with $\alpha_i>0$, group by color, value of $\alpha_i$, and which
endpoint sees $\alpha$ negative.

Each group contains at most one wall. Otherwise two different members
$\alpha,\gamma$ have $|B(\alpha,\gamma)|\ge1$. A value at most $-1$
is impossible by \eqref{eq:dihedral}, since 1 sees both positive
and the specified endpoint sees both negative. If $B(\alpha,\gamma)
\ge1$, interchange their names if needed so some chamber sees
$\alpha$ negative and $\gamma$ positive. Such a chamber exists since
the walls differ. Apply \eqref{eq:dihedral} to $\alpha,-\gamma$.
The infinitely many roots $b_{j+1}'\alpha-b_j'\gamma$ obtained with
recursion multiplier $2B(\alpha,\gamma)$ are positive by their
$i$th coordinate, since $\alpha_i=\gamma_i>0$ and $b_{j+1}'>b_j'$.
All are negative at that chamber, a contradiction.

Let $k_I$ be the number of internal colors and $L_I$ the maximum,
over coordinates, of the number of positive values up to $1/\lambda_I$
in Lemma~\ref{lem:coordinate}. At most $2k_I L_I$ edges have nonzero
$i$th coordinate. All other edges occur in at most $2k_I L_I+1$
blocks whose reflections belong to $W_{I\setminus\{i\}}$, by
Lemma~\ref{lem:height}. The endpoints of any block are at relative
distance at most one, since
otherwise its reflections would generate $U$ by the gallery argument
of Lemma~\ref{lem:gates}. Counting also the exceptional edges gives
\begin{equation}\label{eq:BI}
 B_I=4k_I L_I+1 .
\end{equation}
Every quantity on the right is intrinsic to $W_I$.
\end{proof}

\subsection{Consistency and finiteness}
For distinct $P,Q\in\calP$ and a chamber $x$ we claim
\begin{equation}\label{eq:consistency}
 \min\{d_I(p_P(x),\pi_P(Q)),\ d_I(p_Q(x),\pi_Q(P))\}\le B_I,
\end{equation}
using distance to a set in the indicated coordinates. Suppose both
are larger. Choose ordinary fibers $A,B'$ of $P,Q$ respectively and
let
\[
 a=p_A(x),\qquad b=p_{p_A(B')}(x),\qquad
 c=p_{B'}(x),\qquad e=p_{p_{B'}(A)}(x).
\]
The inner gate images are residues by Lemma~\ref{lem:gates}. Thus
$a,b$ and $c,e$ have relative distances greater than $B_I$ in their
respective fibers.

Every wall $V$ separating $a,b$ cuts $A$ and separates $x$ from
all of $B'$. Indeed it cannot cut $p_A(B')$, since then $b$ would
have the sign of $x$, as does $a$. The gates of $B'$ in $A$ retain
its signs on $V$, proving the separation. Similarly every wall $H'$
separating $c,e$ cuts $B'$ and separates $x$ from all of $A$.
Orient both positively towards $x$. Then $x,a,c,b$ realize,
respectively, $++,+-,-+,--$ for $(V,H')$. In particular for the
last sign pair, $b\in A$ and is on the $B'$ side of $V$. Thus
every such pair crosses. The reflections of the $H'$ generate $Q$
by the gallery argument, and none belongs to $P$ since its wall
misses $A$. At least one fails to commute with $P$, since
otherwise $Q\le N_W(P)$, excluded in Lemma~\ref{lem:gates}. Apply
Lemma~\ref{lem:external} to a reduced gallery from $a$ to $b$ in $A$.
This contradicts its relative endpoint distance and proves
\eqref{eq:consistency}.

For any domain $P$ and domains $X,Y$ different from $P$, set
\[
 d_P^\pi(X,Y)=\diam(\pi_P(X)\cup\pi_P(Y)),\qquad \theta=B_I+3.
\]
Here and below a tagged point as projecting domain gives zero distance.
We check the projection axioms (P0)--(P4) of \cite[Section~4]{BBFS}.
Self-distances are at most one. Symmetry and the triangle inequality
follow from nonemptiness and the diameter formula. For three distinct
domains $P,Q,X$,
\[
 \min\{d_P^\pi(X,Q),d_Q^\pi(X,P)\}\le\theta .
\]
If neither projecting domain is a point, use $x\in R_X$ when $X$
is parabolic and $x=X$ for a tagged chamber. Apply
\eqref{eq:consistency} and allow one for the diameter of each of two
sets. Finally fix $X,Y$ and representative chambers $x,y$ chosen in
this way. If $d_P^\pi(X,Y)>\theta$, their gates have relative distance
greater than one in $X_P$. Walls between the gates generate $P$ and
are among the finitely many walls separating $x,y$. Thus only finitely
many $P$ qualify. This argument applies to any chosen invariant
subfamily $\calP$.

\section{Summing over projections}\label{sec:sum}

\subsection{Modification of the sets}
We now apply Bestvina--Bromberg--Fujiwara--Sisto
\cite[Theorem~4.1, Definition~4.11 and Lemmas~4.12--4.13]{BBFS}
to the metric spaces $X_P$ and the tagged points with the projections
just checked. There are equivariant nonempty modified sets
$\pi'_P(X)$ whose union diameters we denote by $d_P(X,Y)$, satisfying
\begin{align}
 \pi'_P(X)&\subseteq N_\theta(\pi_P(X)),&
 |d_P(X,Y)-d_P^\pi(X,Y)|&\le2\theta,\label{eq:modify}\\
 d_P(X,Q)>t&\ \Longrightarrow\ \pi'_Q(X)=\pi'_Q(P),
 & t&=11\theta .\label{eq:strong}
\end{align}
The implication is for pairwise distinct domains. Indeed the modified
set is the union of old projections indexed by all possible penultimate
domains in a maximal forcing sequence. This description makes the
construction equivariant. Lemma~4.13 of \cite{BBFS} identifies the
index sets and hence the actual sets in \eqref{eq:strong}. Equality
of numerical projection distances alone would not suffice in the
argument below. All new self-distances are at most $t$.

\subsection{An invariant sum}
We formulate the construction for a group $\Lambda$ preserving
$\calP$, to use it again at finite index. Suppose we have functions
$F_P:X_P\times X_P\to\R$, antisymmetric and equivariant as a family,
with triangle error at most $D_0$ and
\begin{equation}\label{eq:local}
 |F_P(a,b)|\le A\,d_I(a,b).
\end{equation}
Triangle error means the absolute sum of the three values around an
oriented triangle. Put $K=5t$ and
$M_0=A(K+2\theta)+2D_0$.

For every $\Lambda$-orbit of triples $(P,A_1,A_2)$ consisting of
a domain and two \emph{ordered} modified projection sets in it, choose
one representative and points $a_i\in A_i$ there. Assign the single
number $F_P(a_1,a_2)$ at that representative to the entire orbit,
writing it as $J_P(A_1,A_2)$. This value is realized by a pair in
the sets at any translate by equivariance. No equivariant choice of
individual points is required. Make the choices independently of
the functions. For chambers $x,y$, write $A_1=\pi'_P(x)$,
$A_2=\pi'_P(y)$, and put
\[
 H_P(x,y)=
 \begin{cases}
 \tfrac12\big(J_P(A_1,A_2)-J_P(A_2,A_1)\big),&d_P(x,y)>K,\\
 0,&d_P(x,y)\le K .
 \end{cases}
\]
The sum $H(x,y)=\sum_{P\in\calP}H_P(x,y)$ is pointwise finite by
\eqref{eq:modify} and finiteness for $d^\pi$. It is invariant,
antisymmetric and linear in the family $(F_P)$. Moreover,
\begin{equation}\label{eq:error}
 |H_P(x,y)-F_P(p_P(x),p_P(y))|\le M_0 .
\end{equation}
In the active case each chosen endpoint is within $\theta$ of the
original singleton by \eqref{eq:modify}, so two triangle errors
and the two endpoint changes cost at most $2D_0+2A\theta$.
In the inactive case the original distance is at most $K+2\theta$.

\begin{lemma}[Six exceptional domains]\label{lem:six}
For a triple $x,y,z$ of chambers at most six summands have nonzero
triangle error. The homogenization of $w\mapsto H(o,wo)$ on
$\Lambda$ is independent of the chamber $o$ and has defect at most
\[
 12(D_0+3M_0).
\]
\end{lemma}
\begin{proof}
If two of the three modified sets in a domain coincide, the
corresponding pair is inactive since its distance is at most $t$.
The other two terms cancel exactly, including their cutoffs. Thus
a contributing domain has three distinct sets and at least one
pair at distance greater than $K$. Repeated chambers already give
zero error.

Fix the pair $x,y$ and consider domains satisfying these two conditions
with $d_P(x,y)>K$. For two of them $P,Q$, at most one of $x,y,z$
can satisfy $d_P(w,Q)>t$. Otherwise \eqref{eq:strong} identifies
two modified sets in $Q$. At least one of $x,y$ must satisfy it by
the triangle inequality. Its distance exceeds $K-t$ and the other
two distances are at most $t$. At $Q$ the far endpoint is the opposite
one, since \eqref{eq:strong} makes the first endpoint have distance
at most $t$ from $P$ there.

Orient $P\to Q$ if $x$ is far at $P$. This gives a tournament. Any
three vertices contain a vertex with an incoming and an outgoing
edge, as the three outdegrees sum to three and cannot all belong to
$\{0,2\}$. For $R\to P\to Q$ we have $d_P(x,R),d_P(y,Q)\le t$,
so $d_P(R,Q)>K-2t$. Yet $d_P(z,R),d_P(z,Q)\le t$, a contradiction.
Thus each of the three pairs accounts for at most two domains.

By \eqref{eq:error} the sum has triangle error at most
$6(D_0+3M_0)$. Invariance gives the same defect bound before
homogenization. Changing $o$ costs at most two triangle errors
and two fixed endpoint terms by invariance, uniformly in the power.
Homogenization gives the assertion.
\end{proof}

\section{Extension and arbitrary rank}\label{sec:extend}

\subsection{Relative extension in finite rank}
Let $S$ be finite and $U=W_I$ infinite irreducible.
Use all conjugates of $U$ and $\Lambda=W$. Suppose $\psi\in\Qh(U)$
vanishes on every proper standard parabolic of $U$. In the coordinates
of $X_P$ take
\[
 F_P(a,b)=\psi(a^{-1}b).
\]
The simultaneous left changes of coordinates make this well defined
and equivariant. Antisymmetry follows from homogeneity. Put
$D_\psi=\Def(\psi)$. The triangle error is at most $D_\psi$, and
spelling $a^{-1}b$ as $m>0$ proper factors gives
$|F_P(a,b)|\le(m-1)D_\psi$. Thus \eqref{eq:local} holds with
$A=D_0=D_\psi$. Lemma~\ref{lem:six} gives a linear homogeneous
extension candidate $\Ext_I^0\psi$ of defect at most $A_I D_\psi$,
where
\begin{equation}\label{eq:AI}
 A_I=12\big[1+3(K+2\theta+2)\big],\qquad
 \theta=B_I+3,\qquad K=55\theta .
\end{equation}

For $w\in U$, the original projections of $1,w^n$ to any domain
$P\ne U$ have diameter at most one by Lemma~\ref{lem:gates}, applied
to the residue $U$. Indeed $P\subseteq U$ would imply equality by
rank. All these terms are inactive after modification. The term at
$U$ differs from $\psi(w^n)$ by the fixed bound \eqref{eq:error}.
Dividing by $n$ proves exact restriction. In addition
\begin{equation}\label{eq:vanish}
 (\Ext_I^0\psi)|_{W_J}=0\qquad\text{if }I\not\subseteq J .
\end{equation}
In this case no conjugate of $U$ is contained in $W_J$, since internal
standardization and Lemma~\ref{lem:normal} would give $I\subseteq J$.
Thus every domain is inactive for pairs in the residue $W_J$.

\subsection{Assembly and the ambient rank}
Now let $I$ be any finite subset. Order the irreducible indefinite
subsets $J_1,\ldots,J_s$ of $I$ by nondecreasing cardinality. For
$\psi\in\Qh(U)$ start with $\Phi_0=0$ on $W$ and set
\begin{equation}\label{eq:assembly}
 \Phi_j=\Phi_{j-1}+\Ext_{J_j}^0
 \left((\psi-\Phi_{j-1}|_U)|_{W_{J_j}}\right).
\end{equation}
To justify \eqref{eq:assembly}, suppose $\Phi_{j-1}$ agrees with
$\psi$ on the subgroups treated so far. Then the residual vanishes
on every proper standard parabolic of $W_{J_j}$. Such a parabolic splits into previously treated
indefinite factors and semidefinite factors. All homogeneous
quasimorphisms vanish on the latter by Lemma~\ref{lem:semi}, and
values add on commuting factors. Equation~\eqref{eq:vanish} ensures
that the new term vanishes on every previously treated subgroup.
Thus $\Phi_s$ agrees with $\psi$ on each factor of $U$ and hence on
$U$. Adding $D_\psi$ to the defect of each partial sum and using
\eqref{eq:AI} bounds the next such quantity by $1+A_{J_j}$ times
the preceding one. We may take
\begin{equation}\label{eq:C}
 C(I)=\max\left\{1,\ \prod_{j=1}^s(1+A_{J_j})-1\right\}.
\end{equation}
All ingredients of this bound refer only to the diagrams on subsets
of $I$.

For arbitrary $S$ take the directed set of finite $F$ with
$I\subseteq F\subseteq S$. Fix one ultrafilter containing every
tail, which exists by the finite intersection property. For each
$F$ fix the linear operator just constructed with target $\Qh(W_F)$.
For a fixed $w\in W$ evaluation at $w$ is defined on a tail, and
there bounded in absolute value by $C(I)D_\psi\ell(w)$ by spelling
$w$ in involutions. Use zero elsewhere and take the real ultralimit.
Using the same ultrafilter and operators for all $w,\psi$ preserves
linearity. Each homogeneity, defect and restriction test involves
finitely many words and holds on a tail, so the limit gives the
claimed operator even for uncountable $S$. Conjugation transports
it to arbitrary finite-rank parabolics.

For a real finite chain in $U$ apply \eqref{eq:bavard} to each
witness on $U$ and its extension. A positive defect cannot become
zero on extension, by restriction. This gives the first inequality
of \eqref{eq:distortion}, and functoriality gives the second.

\subsection{Bounded cohomology}
For any Coxeter group $G$ one has $H^2(G;\R)=0$ for trivial real
coefficients. Indeed, in a central extension by $\R$ every simple
generator has a unique involutive lift, by adjusting its square
using unique divisibility by two. For a pair of lifts $\hat s,\hat t$
with $m_{st}<\infty$, the element $(\hat s\hat t)^{m_{st}}$ is
central and conjugation by $\hat s$ inverts it. Thus it is trivial.
The lifts satisfy the presentation and split the extension. To see
the cocycle statement directly, a normalized real cocycle $\omega$
defines the product
$(a,g)(b,h)=(a+b+\omega(g,h),gh)$ on $\R\times G$. A splitting
$g\mapsto(-f(g),g)$ gives $\omega(g,h)=f(g)+f(h)-f(gh)$.
Normalization only subtracts a constant coboundary.

In particular every bounded 2-cocycle is an ordinary coboundary
$\delta f$ of a quasimorphism. Homogenizing $f$ changes the cocycle
by a bounded coboundary. Conversely, if $\delta\phi$ for homogeneous
$\phi$ is a bounded coboundary, $\phi$ differs from a homomorphism
by a bounded function. There are no nonzero real homomorphisms
and a bounded homogeneous function vanishes. Thus the natural map
$\phi\mapsto[\delta\phi]$ identifies $\Qh(G)$ with $H_b^2(G;\R)$.
For the quotient norm,
\[
 \|[\delta\phi]\|_\infty\le\Def(\phi)\le 2\|[\delta\phi]\|_\infty .
\]
Indeed for the second inequality take representatives $\delta(\phi+f)$
with $f$ bounded and homogenize. The identification commutes with
restriction, so $\Ext_I$ gives a bounded linear section there as well.
This proves Theorem~\ref{thm:C}.

\begin{corollary}\label{cor:coh}
For any Coxeter system $H_b^2(W;\R)\ne0$ if and only if some finite
irreducible subdiagram is indefinite. In that case this space is
infinite dimensional.
\end{corollary}
\begin{proof}
For such a subdiagram the finite-rank group is irreducible,
nonspherical and nonaffine. Caprace and Fujiwara
\cite[Theorem~1.1]{CapF} give infinitely many linearly independent
quasimorphisms modulo bounded functions and homomorphisms. Indeed
the group acts Weyl-transitively on its own thin building, where
the Weyl distance of $x,y$ is $x^{-1}y$. Homogenization identifies
the quotient with $\Qh$ here, and the section injects it into the
ambient space. If there is no such subdiagram, every finite-rank
standard parabolic is a product of semidefinite factors.
Every homogeneous quasimorphism restricts to zero on each such
subgroup by Lemma~\ref{lem:semi}, and they cover $W$.
\end{proof}

\subsection{Positivity without rank assumptions}
A finite chain in an arbitrary parabolic is carried, after conjugation,
by a finite-rank standard subgroup of it. Apply \eqref{eq:distortion}
from that subgroup both to the parabolic and to $W$. Thus positivity
is equivalent in all three groups, and for integral chains the test
of Theorem~\ref{thm:A} in any such finite diagram gives the answer.
For elements the zero case still has bounded reflection lengths of
powers, and positive $\scl$ still implies positive $\stl,\srl$.

For one connected example without a gap, take disjoint cycles
$C_{2m+1}$ for $m=2,3,\ldots$ and join a designated vertex of each
to the designated vertex of the next by one edge. Give every edge
label $\infty$ and every other pair label 2. This diagram is locally
finite. Killing the generators outside a given cycle is a retraction,
so inclusion and retraction preserve both $\scl$ and $\stl$ there.
Theorem~\ref{thm:B} gives elements with both lengths positive and
tending to zero in this single group. Local finiteness here concerns
the graph.

\section{Finite-index subgroups}\label{sec:virtual}

Let $\Gamma\le W$ have finite index with $0<d<\infty$. In this
section the zero test uses conjugacy under $\Gamma$, and the affine
components must be retained. For example the translation subgroup
of an infinite dihedral group is infinite cyclic, so a generator
has infinite intrinsic $\scl$ and zero ambient $\scl$.

\subsection{The corrected test}
Set $K_0=H\cap\core_W(\Gamma)$, where the core is the intersection
of all conjugates of $\Gamma$. This is normal, torsion-free and of
finite index. For each irreducible affine parabolic $P$, transport
the kernel in Lemma~\ref{lem:semi} to $T_P\lhd P$. This is well
defined by Lemma~\ref{lem:normal}, since the perpendicular factor
acts trivially. Set $T_P^0=T_P\cap K_0$. Fix a common positive
multiple $N$ of the exponent of $W/K_0$ and the indices $[P:T_P]$
over the finitely many affine standard types.

For $c=\sum_i g_i$ in $\Gamma$ first split each $g_i$ in
$\Pc_W(g_i)$ and take the $N$th power of each component.
The resulting factors all lie in $K_0$, finite-order factors are
trivial and affine factors belong to the corresponding $T_P^0$.
For $\phi\in\Qh(\Gamma)$ the sum of its values on these powered
factors is $N\phi(c)$, since they commute within each term.

For the indefinite terms use the test of Theorem~\ref{thm:A} on
these powers with all conjugators restricted to $\Gamma$. For
the affine terms choose a representative $P$ of each $\Gamma$-orbit
of irreducible affine parabolics. Transport the terms in the orbit
to $T_P^0$ by $\Gamma$-conjugacy and sum to $v_P$ in additive
coordinates. Using $N_W(P)=P\times P^\perp$, put
\[
 L_P=\operatorname{pr}_P N_\Gamma(P),\qquad F_P=L_P/T_P^0 .
\]
Here $T_P^0$ is normal of finite index in $L_P$, and the finite
group $F_P$ acts by conjugation on the lattice $T_P^0$. The additional
test is the vanishing, for each orbit, of the unnormalized Reynolds sum
\begin{equation}\label{eq:reynolds}
 \mathcal R_P(v_P)=\sum_{\sigma\in F_P}\sigma v_P .
\end{equation}
Changing the transport of any summand acts on it by an element of
$F_P$, so the result is independent of these choices.

\begin{theorem}\label{thm:finite}
For an integral chain in $\Gamma$, $\scl_\Gamma(c)=0$ precisely
when every indefinite class sum and every sum \eqref{eq:reynolds}
vanishes. There is a constant $c_\Gamma>0$ bounding all finite
positive values from below.
\end{theorem}
\begin{proof}
For a retained indefinite class align powers by $\Gamma$-conjugators
as in Section~\ref{sec:collect}. The aligned terms already belong
to $K_0$ by normality. In their common closure $P$ they belong to
the centralizer in $K_0\cap P$ of a common power. This is infinite
cyclic by Lemma~\ref{lem:recovery}, since it is a subgroup of the
cyclic centralizer there and contains the common power. Thus their
coefficients with respect to its generator are integers. Its generator
belongs to $\Gamma$ and has closure $P$. A zero class sum kills all
homogeneous evaluations. The discarded achiral terms also vanish.

The restriction of a homogeneous quasimorphism of $\Gamma$ to
$T_P^0$ is an $F_P$-invariant homomorphism. Indeed each action is
realized by a normalizer in $\Gamma$, with the perpendicular part
acting trivially. Hence \eqref{eq:reynolds} equal to zero kills
the evaluation on $v_P$. If both tests vanish then all homogeneous
evaluations vanish. This includes real characters, so the chain is
a real boundary, and \eqref{eq:bavard} gives zero.

Suppose first that an indefinite class survives. Select maximum
rank and then maximum period as before, now using $\Lambda=\Gamma$
for all pattern translates. The comparison gives exactly the required
$\Gamma$-conjugacies. No affine term can contain such a pattern on
its axis in any color. The recovered indefinite parabolic would be
contained in an affine one, impossible by internal standardization
and positive semidefiniteness of each restricted form. Bounded
orbits give zero. Thus the detector has defect at most $6\kappa$
and absolute value at least $1/(N(d+2))$ on $c$.

It remains to detect a nonzero \eqref{eq:reynolds} when all indefinite
classes cancel. Fix a basis of $T_P^0$ and compose $\mathcal R_P$
with a coordinate nonzero on $\mathcal R_P(v_P)$ to obtain an
invariant character $\lambda:T_P^0\to\Z$ with $|\lambda(v_P)|\ge1$.
By \eqref{eq:transfer}, composing transfer from $L_P$ to $T_P^0$
with $\lambda$ and dividing by $[L_P:T_P^0]$ gives a real character
$\chi$ of $L_P$ extending $\lambda$.

Apply Sections~\ref{sec:gates} and~\ref{sec:sum} with
$\Lambda=\Gamma$ and just the orbit of $P=gW_Ig^{-1}$. The argument
for \eqref{eq:BI} includes affine type, where the positive vector
$v$ is a null vector. Equation~\eqref{eq:dirichlet} then shows
that every proper coordinate restriction is positive definite,
by connectivity. Thus all proper standard parabolics of $W_I$
are finite, and $Y_I$ is finite. Identify the chosen fiber $Pg$
with $P$ using origin $g$ and the transported generating alphabet.
An element of $N_\Gamma(P)$ acts on the identified coordinates by
left multiplication by its projection in $L_P$, since the perpendicular
factor merely changes the fiber.

Choose representatives $r$ of the finitely many left $L_P$-orbits
in $P$ and define $f(lr)=\chi(l)$ for $l\in L_P$. Then
$f(lx)=\chi(l)+f(x)$. Its increments under right multiplication
by the finite relative alphabet are bounded, since they depend
only on the representative and the letter. Let $A$ be a Lipschitz
constant. The difference $f(y)-f(x)$ is invariant under the
projected stabilizer and so transports consistently to all domains
in the orbit. These functions have zero triangle error. By
Lemma~\ref{lem:six} the resulting homogeneous detector has defect
at most
\begin{equation}\label{eq:affdefect}
 36A(K+2\theta),
\end{equation}
where $K=55\theta$ is the cutoff for this type.

On $T_P^0$ the detector equals $\lambda$. Indeed use $g$ as base
chamber. The difference on the chosen domain for $u^n\in T_P^0$
is $n\chi(u)$ before the bounded error \eqref{eq:error}, and all
other domains are inactive by Lemma~\ref{lem:gates}. For a term
in a different affine orbit use a base chamber in its own fiber,
permitted by Lemma~\ref{lem:six}. No member of the selected orbit
can lie in its stabilizer, since an irreducible affine parabolic
has only finite proper parabolics. Thus every projection is inactive
and this term contributes zero. By conjugacy invariance and the
indefinite cancellations the detector evaluates to $\lambda(v_P)/N$
on $c$.

There are finitely many $\Gamma$-orbits to consider, since each
$W$-orbit splits into at most $[W:\Gamma]$ of them. In each there
are finitely many preselected coordinate characters. Let $D_*$ be
the maximum of 1 and all the bounds \eqref{eq:affdefect} for these
choices. On real boundaries \eqref{eq:easy} now gives the positive
lower bound
\[
 c_\Gamma=\min\left\{
    \frac{1}{12\kappa N(d+2)},\ \frac{1}{2ND_*}\right\}.
\]
A chain outside the real boundaries has infinite $\scl$, as stipulated
in Section~\ref{sec:lengths}. This proves both claims.
\end{proof}

\subsection{A normal subgroup detecting every element}
\begin{corollary}\label{cor:virtual}
There exists a finite-index normal subgroup $\Gamma_0\lhd W$ on
which every nonidentity element has a nonzero homogeneous
quasimorphism evaluation.
\end{corollary}
\begin{proof}
Use the kernel $\Gamma_0$ of reduction modulo $3^jR$ for $j$
sufficiently large. This lies in $H$. For each standard irreducible
affine factor with matrix $G=2B$ on its span, the finitely many
matrices $Gu$ of Lemma~\ref{lem:semi} unequal to $G$ stay unequal
modulo $3^jR$ for large $j$. Choose one $j$ for all standard affine
types. The perpendicular factor acts trivially on the span. Therefore
every normalizer in $\Gamma_0$ of such a factor projects into its
translation subgroup. This holds on conjugates by normality, so
the action in \eqref{eq:reynolds} is trivial for $\Gamma_0$.

For an infinite-order indefinite component, a conjugator in $\Gamma_0$
reversing a nonzero power normalizes its closure $P$ by
Lemma~\ref{lem:normal}. Standardize $P$ by conjugation. Write the
conjugator as $u t$ in $P\times P^\perp$. A further power of the
component lies in $H$ and translates on a color tree. The conjugator
preserves the color, reverses the axis, and its square fixes every
axis edge. Hence $u^2$ centralizes the extreme labels of a recovery
segment, since $t$ commutes with $P$. Lemma~\ref{lem:central} makes
$u^2$, and thus $u$, of finite order. But $u$ acts as the identity
modulo $3R$ on its own faithful span since $t$ acts trivially there.
The proof of Lemma~\ref{lem:congruence} over the ambient ring gives
$u=1$, impossible for reversal.

Finally $\Gamma_0$ is torsion-free. A nonidentity element has at
least one infinite component. Different such factors are never
conjugate, so no two cancel in either test and a nonzero translation
survives its Reynolds sum. The detectors of Theorem~\ref{thm:finite}
give the assertion, allowing a real character.
\end{proof}

\section{A label-independent gap for triangle groups}\label{sec:triangles}

Theorem~\ref{thm:finite} and Corollary~\ref{cor:virtual} establish
the finite-index assertions of Theorem~\ref{thm:D}. We now prove
the independent assertion for triangle groups.
Chen and Heuer \cite[Theorem~A and Section~2.3]{CHorb} treat
elements in compact hyperbolic 2-orbifolds with cone singularities,
including a separate analysis for the sphere with three cone points.
Here we work with mirrors and arbitrary integral chains in the full
reflection group. We adapt the discounted path construction of
Calegari and Fujiwara \cite{CF}. All geometric constants will be
independent of the triangle.

\subsection{The reflection action}
A reducible rank-three system has only semidefinite factors, since
each factor has rank at most two. The same zero conclusion holds
in spherical and affine type. In the remaining case, with labels
$p,q,r$, there is a hyperbolic triangle of angles
$\alpha=\pi/p,\beta=\pi/q,\gamma=\pi/r$, allowing zero angles.
Indeed $B$ has nonnegative principal minors of size at most two.
Its determinant is
\[
 -4\cos\frac{\alpha+\beta+\gamma}{2}
    \cos\frac{\alpha+\beta-\gamma}{2}
    \cos\frac{\alpha-\beta+\gamma}{2}
    \cos\frac{-\alpha+\beta+\gamma}{2}.
\]
Thus indefiniteness gives $\alpha+\beta+\gamma<\pi$.
We use curvature $-1$. See Nugent and Voight \cite[Sections~1--2]{NV}
for triangle group conventions.

Here are details of the tessellation. Glue copies of the triangle
indexed by $w\in W$ across side $s$ to the copy indexed by $ws$,
leaving ideal vertices out. Reflection in the sides gives a developing
map to $\Hyp$ by the presentation. This is a local isometry away
from vertices, and also at a vertex of angle $\pi/m$, since the two
incident generators have dihedral subgroup of order $2m$. Indeed
the incident copies form the corresponding coset and their link
is the alternating cycle of length $2m$. At each ideal vertex choose
a small horoball sector disjoint from the other sectors and from the
opposite side. In coordinates taking the vertex to infinity the
sector is a vertical strip above a horizontal line. The alternating
infinite dihedral subgroup glues these strips to full horoballs.
The resulting surface is complete. Depth into these horoballs,
extended by zero outside, is 1-Lipschitz, so a Cauchy sequence has
bounded depth. Up to the isometric action of $W$ this region lies
in a compact truncated triangle. It therefore has a uniform positive
radius of local hyperbolic charts, by compactness, and a Cauchy tail
converges in such a chart. A local isometry from a connected complete
surface to $\Hyp$ is a covering, by extending geodesic lifts and
lifting radial segments in disks. Since $\Hyp$ is simply connected,
the developing map is an isometry. In particular the action is
faithful, discrete and properly discontinuous.

The orientation-preserving subgroup $W^+$ has quotient the double
of the triangle, a sphere with three marked points (cones or cusps),
at most one of cone order two. Elliptic isometries in the group
have finite order by discreteness. Parabolic isometries of $\Hyp$
are peripheral here. In fact their displacement tends to zero along
a ray to their fixed point, as seen by putting that point at infinity.
If the ray returned infinitely often to the compact truncated part
of the quotient, bring the corresponding points into a fixed compact
set upstairs. Proper discontinuity gives only finitely many conjugates
moving points of this set by at most one. A subsequence would give a
fixed conjugate fixing a limit point in $\Hyp$, impossible. A tail
of the ray thus lies in a single lifted cusp and has its ideal point
as endpoint. The stabilizer of that ideal point preserves the chosen
horoball, since distinct lifted horoballs have disjoint interiors.
It is the infinite dihedral group of the strips, by simple transitivity
on chambers and the strip construction. A parabolic translation is
therefore reversed by a mirror. These terms vanish on homogeneous
quasimorphisms. The remaining infinite-order isometries are axial,
either hyperbolic translations or glide reflections.

\subsection{A lower bound on translation lengths}
For the systole of triangle groups see Philippe \cite{Phi}. We include
a weaker bound with an elementary proof that also covers cusps.

\begin{lemma}\label{lem:systole}
A hyperbolic translation in $W^+$ has length at least $1/10$.
Every axial isometry in $W$ has length at least $1/20$.
\end{lemma}
\begin{proof}
Suppose an axis of a translation of length $a<1/10$ meets a distinct
$W^+$-translate of itself. Move the intersection to $i$ in the upper
half-plane. Positive-trace lifts $A,B$ of the two translations in
$\mathrm{SL}_2(\R)$ are orthogonal conjugates of
$\operatorname{diag}(e^{a/2},e^{-a/2})$. Their operator norm distances
from the identity are less than $1/10$, since
$e^{1/20}\le(1-1/20)^{-1}$. Set $B_0=B$, $B_{j+1}=[A,B_j]$. The
identity
$[A,B_j]-1=(AB_j-B_jA)A^{-1}B_j^{-1}$ gives inductively
\[
 \|B_{j+1}-1\|\le
 \frac{2\|A-1\|\|B_j-1\|}{(1-1/10)^2}.
\]
Thus $B_j\to1$. If $[A,B_j]$ commutes with $A$, then
$B_j A^{-1}B_j^{-1}=A^{-1}[A,B_j]$ is hyperbolic with the same axis
as $A$. So $B_j$ preserves that axis. It cannot exchange its ends,
since an orientation-preserving exchange is a half-turn of trace
zero, excluded by the norm bound. Thus $B_j$ commutes with $A$.
By backward induction discreteness would force $B$ to commute with
$A$, contradicting the distinct axes.

Consequently the axis modulo its full stabilizer in $W^+$ embeds
in the underlying quotient. The map is injective by nonintersection
and its domain is compact since it admits a nonzero translation.
Any cone point hit would have its local rotation preserving the
line, hence must be of order two and give an endpoint of the
quotient interval. An interval has two distinct endpoints, impossible
here. A circle avoids the three marked points. By separation on
the sphere, one complementary disk contains at most one marked point.
The circle thus has trivial or peripheral monodromy, elliptic or
parabolic in the latter case. Yet its lift along the axis has
nonzero translation monodromy. This contradiction proves the first
bound. Squaring a glide doubles its translation length and proves
the second.
\end{proof}

\subsection{Discounted paths}
Fix a directed geodesic segment $\sigma$ of length $T\ge4096/20$.
For a piecewise geodesic path one may mark directed $W$-translates
of $\sigma$ with disjoint interiors in the path parameter. Its cost
is length minus the number of marks. Let $\rho(x,y)$ be the infimum
of costs over paths and markings from $x$ to $y$. It is nonnegative,
invariant, at most the ordinary distance and satisfies the directed
triangle inequality by concatenation. In particular it is 1-Lipschitz
in either endpoint.

\begin{lemma}\label{lem:discount}
The function $f(x,y)=\rho(y,x)-\rho(x,y)$ has triangle error at
most 105. On a marked path between distinct endpoints within
$\epsilon<1$ of the infimum, each marked segment lies within 15 of
the complete line through the endpoints and projects forward onto
that line oriented from start to finish.
\end{lemma}
\begin{proof}
Replace a subarc of length $s$ and endpoint distance $b$ by its
chord. This loses at most $s/T$ internal marks and at most two
straddling marks, so
\[
 s\le b+s/T+2+\epsilon\le b+s/2+3,\qquad s\le2b+6 .
\]
Use Fermi coordinates about the complete line, with metric
$dr^2+\cosh^2 r\,dt^2$. An excursion outside $|r|\le3$ has endpoints
at distance at most $6+s/8$, since its foot coordinate varies by
at most $s/\cosh 3$ and $\cosh 3>8$. Therefore $s\le24$, and
$|r|\le3+12=15$ throughout. Every chord point is within 15 of the
path by continuity of the foot coordinate. Cutting at such a nearby
point loses at most one mark. By the endpoint bounds and passage
to the infimum, for $z\in[x,y]$,
\[
 0\le\rho(x,z)+\rho(z,y)-\rho(x,y)\le31 .
\]
The splitting error for $f$ is thus at most 31 in absolute value.

For a triangle of side lengths $u+v,u+w,v+w$ take the three points
cutting the sides into these indicated lengths from their common
vertices. The two points at distance $u$ from the first vertex
have mutual distance $b$ satisfying, by the hyperbolic cosine law,
\[
 \cosh b-1=
 \frac{2\sinh^2 u\,\sinh v\,\sinh w}{\sinh(u+v)\sinh(u+w)}
 \le 2 .
\]
Indeed $\sinh(u+v)\ge\sinh u\,\sinh v$, and similarly for $w$.
Degeneracies follow by continuity. Thus each pair of cut points is
within 2. Split the oriented sum at these points and cancel at the
vertices, using that $f$ is 2-Lipschitz in either endpoint. The total
error is at most $3(31+4)=105$.

Finally an arc with equal foot coordinates at its ends has length
at most $2\cdot30+6=66$. The foot coordinate on a geodesic segment
is strictly monotone or constant, since its level sets are disjoint
perpendicular geodesics. A constant marked segment is too long.
If a mark projected backwards and its starting coordinate were at
most the final coordinate of the path, that starting coordinate would
be reached again after the mark. Otherwise the final coordinate
was reached before the mark. Either case puts the mark inside an arc
of length at most 66, whereas $T>66$.
\end{proof}

The homogenization of $w\mapsto f(o,wo)$ has defect at most 210,
and is independent of $o$ by endpoint Lipschitz bounds.

\subsection{Long overlaps, including glides}
\begin{lemma}\label{lem:axial}
Let $a,b\in W$ be axial with lengths $p\ge q>0$. If a segment of
length $4096p$ on the axis of $a$ lies within 15 of the complete
axis of $b$, the axes coincide.
\end{lemma}
\begin{proof}
Parametrize the first axis by signed arclength with origin at the
segment midpoint $o$. The signed hyperbolic sine $F(s)$ of distance
to the second axis satisfies $F''=F$. In the hyperboloid model it
is the Lorentz inner product of the unit-speed geodesic with a fixed
unit spacelike normal. Put $L=2048p$. For $|s|\le10p$ interpolation
between the endpoints gives
\[
 \begin{aligned}
 |F(s)|&\le\sinh(15)\,
  \frac{\sinh(L-s)+\sinh(L+s)}{\sinh(2L)}
  =\sinh(15)\frac{\cosh s}{\cosh L}\\
 &\le 2e^{-(2048-10)p}\sinh(15)<2^{-75}.
 \end{aligned}
\]
Here $(2048-10)p>90$ by Lemma~\ref{lem:systole}. Distance itself
is therefore at most $\delta=2^{-75}$ in this middle interval.

Orient the first axis by $a$ and the second to make projection
increasing. A constant projection is impossible since the middle
interval has length $20p>2\delta$. Let the signed step of $b$ be
$\eta q$, $\eta\in\{1,-1\}$. For two points of the first axis
separated by the predicted step $\pm\eta q$ in the middle interval,
the signed separation of their feet differs from this step by
at most $2\delta$, by monotonicity and the triangle inequality.
The actual $b^{\pm1}$ takes the first foot exactly that signed step
along the second axis. Allowing $\delta$ at both ends, its move on
the first point differs from the predicted point by at most
$4\delta$. This estimate uses only its action on the axis, so
includes a glide. Steps of $a^{\pm1}$ on the first axis are exact.
Earlier errors persist without enlargement under isometries.

Let $h=[a,b]$. The predicted total displacements of $h$ and
$[a^2,h]$ vanish. A commutator loop for $h$ or $h^{-1}$ stays
within $p+q$ of its start, and the two outside powers shift a loop
by at most $2p$. Thus all predicted positions starting at $o$ are
within $4p$ of $o$. Counting the two and four $b$-steps respectively
gives
\[
 d(o,ho)\le8\delta,\qquad d(o,[a^2,h]o)\le16\delta .
\]
Both words preserve plane orientation and neither is hyperbolic by
Lemma~\ref{lem:systole}.

If $h$ is nontrivial elliptic, its center and the center of
$a^2 h a^{-2}$ are distinct, since $a^2$ is hyperbolic. Put them at
$i,t^2 i$ in the upper half-plane, $t>1$. The rotations have the same
angle $\xi$. Conjugating the rotation matrix with diagonal entries
$\cos(\xi/2)$ and off-diagonal entries $\pm\sin(\xi/2)$ by
$\operatorname{diag}(t,t^{-1})$ and multiplying by its original
inverse gives trace
\[
 2+\sin^2(\xi/2)(t-t^{-1})^2>2 .
\]
This would make $[a^2,h]$ hyperbolic. If $h$ is parabolic, it cannot
share a fixed point with $a^2$. Otherwise in coordinates with that
point at infinity conjugating a horocyclic translation by powers
of a dilation gives nontrivial translations tending to the identity.
Write $h(z)=z+u$ and take a determinant-one lift of $a^2$ with
lower-left entry $c\ne0$. Multiplication gives commutator trace
$2+c^2u^2>2$, again impossible. Thus $h=1$. Commuting axial
isometries preserve each other's unique axes, so the axes coincide.
\end{proof}

\subsection{The chain estimate}
The end-preserving stabilizer of an axial line maps by signed
displacement to a discrete subgroup of $\R$. Indeed the pointwise
kernel has order at most two, and isometries above a compact
displacement interval form a compact set, as seen in Fermi
coordinates. A nontrivial kernel element is reflection in the line
and commutes with all end-preserving motions on it. Lift the least
positive displacement to a group element $a$. Every axial element
on the line is a power of $a$ times a kernel element. Two axial
elements have conjugate nonzero powers up to sign exactly when
their axes are in the same $W$-orbit, since squaring removes the
kernel. An end exchange reverses a square.

Discard the lines admitting end exchanges, as well as elliptics
and peripheral terms. For each remaining orbit choose a line,
transport the terms there and collect their signed integer powers
of the lift. The possible kernel factor has zero homogeneous value.
If all totals vanish, \eqref{eq:bavard} gives zero. Equivalently,
on common even multiples one can kill the finite kernels, rearrange
the powers on each line and write reversed powers as commutators,
as in Section~\ref{sec:collect}. Otherwise orient
the surviving lifts to give positive coefficients and choose one
of maximal translation length $p$, say $a$. Take as $\sigma$ a
forward segment of length $4096p$ on its axis.

A marked translate on an almost minimizing path along endpoints
of any other surviving axis, in either direction, would identify
its orbit with that of the chosen axis by Lemmas~\ref{lem:discount}
and~\ref{lem:axial} applied to the conjugate of $a$. A mark on an almost minimizing path between points of the chosen
axis in reverse order would, by the same lemmas and the forward
projection condition, give an end exchange.
Thus on all these forbidden paths the cost infimum equals ordinary
distance, by taking $\epsilon$ arbitrarily small. On the forward
geodesic from the initial point of $\sigma$ to its $a^n$-image
there are at least $\lfloor n/4096\rfloor$ disjoint marks, using
translates by $a^{4096j}$. The homogenized value is therefore at
least $1/4096$ on $a$ and zero on the other surviving lifts. The
integral coefficient is at least one. With defect at most 210 this
gives
\[
 \scl_W(c)\ge\frac{1}{2\cdot210\cdot4096}
     =\frac{1}{1{,}720{,}320}.
\]
This completes Theorem~\ref{thm:D}. For a positive element value
of $\stl$ or $\srl$ the lower bound doubles by Theorem~\ref{thm:A}.

\section{Open questions}

\begin{enumerate}
\item Is $\srl(w)$ always rational \cite[Question~1.18]{FFLM}?
Jaspars \cite[Theorem~1.1]{Jas} proves rationality for virtually
free Coxeter groups. Avery and Chen \cite[Theorem~B]{AC} prove it
for stable torsion length in free products of finite groups. In a
free product of copies of $C_2$ every nonidentity torsion element
is a reflection, by cyclic reduction.
\item Is there one positive element gap for $\srl$ independent of
rank and labels? In \eqref{eq:deletion} the torsion factors are
conjugate to products of commuting letters. Their reflection lengths
can grow with the rank.
\item Does restriction of homogeneous quasimorphisms admit a bounded
linear section for every infinite-rank parabolic source? The
ultrafilter in Section~\ref{sec:extend} keeps the source fixed.
The constants in \eqref{eq:C} give no uniform control for an
exhaustion of the source.
\end{enumerate}

\subsection*{Computations and use of AI}
The accompanying program \texttt{verify\_certificates.py} checks
finite examples using exact arithmetic. The proofs of the bounds
above are independent of these computations. Generative AI tools were used
to develop and check mathematical arguments, draft the manuscript
and prepare the program. The author takes responsibility for the
contents.

\end{document}